\newif\ifzh
\zhfalse
\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{mathpazo}
\newcommand{\bi}[2]{#1}
\usepackage[left=26mm,right=26mm,top=25mm,bottom=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{microtype,enumitem,booktabs,array,longtable,xurl}
\usepackage[hidelinks,unicode,bookmarksnumbered]{hyperref}
\usepackage{fancyhdr}
\setlist{leftmargin=*,itemsep=2pt,topsep=4pt}
\numberwithin{equation}{section}
\numberwithin{table}{section}
\numberwithin{figure}{section}
\newtheorem{theorem}{\bi{Theorem}{}}[section]
\newtheorem{lemma}[theorem]{\bi{Lemma}{}}
\newtheorem{proposition}[theorem]{\bi{Proposition}{}}
\newtheorem{corollary}[theorem]{\bi{Corollary}{}}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{\bi{Definition}{}}
\newtheorem{example}[theorem]{\bi{Example}{}}
\theoremstyle{remark}

\newcommand{\Q}{\mathbb Q}\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}\newcommand{\Af}{\mathbb A_f}
\newcommand{\calC}{\mathcal C}\newcommand{\calD}{\mathcal D}
\newcommand{\calF}{\mathcal F}

\DeclareMathOperator{\Mat}{Mat}\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\End}{End}\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Amp}{Amp}\DeclareMathOperator{\Gen}{Gen}
\DeclareMathOperator{\Cl}{Cl}
\DeclareMathOperator{\nrd}{nrd}\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\rad}{rad}\DeclareMathOperator{\Stab}{Stab}
\DeclareMathOperator{\Ad}{Ad}\DeclareMathOperator{\Sym}{Sym}

\hypersetup{pdfauthor={Chunqing Liu, Chuyu Liu},
pdftitle={\bi{Compatible Lattices and Rectangular Amplifications of Integral Composition Tensors}{}},
pdfkeywords={Arithmetic Tensor Geometry (ATG), compatible lattice, amplification, reduced norm, coherent descent}}

\begin{document}
\title{\bi{Compatible Lattices and Rectangular Amplifications\\of Integral Composition Tensors}{}}
\author{Chunqing Liu\qquad Chuyu Liu}
\date{}
\maketitle
\begin{abstract}
\bi{We study composition on three arbitrary full integral lattices over a separable rational algebra. The algebra may be noncommutative, the edge lattices need not be projective, and integral multiplication need not be surjective. Three intrinsic adjoint orders, their locally free class sets and stable reduced-norm quotients, and one simultaneous stabilizer action determine the complete marked diagram of rectangular amplifications, including all target classes and joint fibres. Three normalized single-vertex amplifications retain exactly the information retained by every nonidentity amplification. A double-orbit formula describes the permanently invisible fibres, and the least number of freely chosen proper observations has exact spectrum \(0,1,2,3,\infty\). All values occur in arithmetic tensors. In particular, a nonmaximal Hurwitz order gives a sixty-class genus with fifty-five singleton fibres and one five-class fibre invisible to every proper amplification. A finite affine atlas handles unmarked classes. Actual coherent descent requires a separate arithmetic automorphism extension, which can be nonsplit even when its finite coarse counterpart splits.}
{}
\end{abstract}
\noindent\textbf{\bi{Keywords}{}.} Arithmetic Tensor Geometry (ATG);
\bi{integral composition tensor; compatible lattice; rectangular amplification; reduced norm; coherent descent}{}.
\par\smallskip
\noindent\textbf{\bi{2020 Mathematics Subject Classification}{}.}
16H10, 11R52, 15A69; 11R54, 16D90.

\section{\bi{The classification problem and main results}{}}\label{sec:intro}
\bi{Composition requires a change of basis at a common vertex to agree on both incident edges. Consequently three independently classified lattices do not determine the integral tensor. Matrix amplification introduces additional simultaneous changes of basis and can erase global information while preserving every local type. Our aim is a single finite configuration describing all these losses and every possible joint recovery.}
{}

\begin{definition}[\bi{Compatible lattices and markings}{}]\label{def:tensor}
\bi{Let \(A\ne0\) be a finite-dimensional separable associative unital \(\Q\)-algebra, \(F=Z(A)\), and \(n_1,n_2,n_3>0\). An integral composition tensor is}
{}
\begin{equation}\label{eq:tensor}
 T:L_{12}\times L_{23}\longrightarrow L_{13},\quad (x,y)\longmapsto xy,\qquad
 L_{ij}\subset\Mat_{n_i,n_j}(A),\quad L_{12}L_{23}\subseteq L_{13},
\end{equation}
\bi{where every \(L_{ij}\) is a full \(\Z\)-lattice. All vertices and tensor sites are labelled. An isomorphism is a triple of lattice isomorphisms \(f_{ij}\) satisfying \(f_{13}(xy)=f_{12}(x)f_{23}(y)\); the inputs are not exchanged. A marking identifies the rational centroid with \(F\), and marked isomorphisms preserve this identification. Thus an \(A\)-marking is an inner coefficient marking: inner coefficient automorphisms are absorbed by vertex transformations, and noncentral elements of \(A\) are not externally framed.}
{}
\end{definition}

\bi{If the zero algebra is allowed, its only tensor is zero and its genus and every amplification layer are singletons; we henceforth treat the nonzero case.}{}

\bi{A rational type is an isomorphism class over \(\Q\); a marked local type is an isomorphism class over a specified \(\Z_p\) retaining the centre marking. The marked genus \(\Gen_A(T)\) consists of integral classes rationally and at every finite prime marked-isomorphic to \(T\). The unmarked genus \(\Gen(T)\) requires rational and local unmarked isomorphism and allows independent centre actions at different primes. Actual integral isomorphisms form a groupoid. Nonmaximal adjoint orders, nonprojective and noninvertible edge lattices, and finite-index product images are all allowed.}
{}

\begin{definition}[\bi{Amplification and observations}{}]\label{def:amp}
\bi{For \(\mathbf m=(m_1,m_2,m_3)\in\Z_{>0}^3\), define}
{}
\begin{equation}\label{eq:amp}
 \Amp_{\mathbf m}T:
 \Mat_{m_1,m_2}(L_{12})\times\Mat_{m_2,m_3}(L_{23})
 \longrightarrow\Mat_{m_1,m_3}(L_{13}),\quad
 (X,Y)\longmapsto\left(\sum_{b=1}^{m_2}X_{ab}Y_{bc}\right)_{a,c}.
\end{equation}
\bi{It is proper if \(\mathbf m\ne(1,1,1)\), and uniform if \(m_1=m_2=m_3\). An observation records the target integral class, not a chosen comparison arrow. Separate observations can therefore use separate target isomorphisms.}
{}
\end{definition}

\bi{This model differs from exact conversion with an unknown catalyst returned entry by entry \cite{LiuLiu0,LiuLiu1}. Here all auxiliary matrix sizes are prescribed and the maps are integral isomorphisms. It also differs from asymptotic tensor restrictions \cite{Strassen} and simultaneous adelic comparison \cite{OpenAI11,OpenAI14}.}
{}

\bi{Put \(S_i=\Mat_{n_i}(A)\), \(H_i=S_i^\times\), and \(H=\prod_iH_i\), interpreted as restriction-of-scalars groups when taking rational or adelic points. Define}
{}
\begin{align}
 \mathcal E_1&=\{a\in S_1:aL_{12}\subseteq L_{12},\ aL_{13}\subseteq L_{13}\},\notag\\
 \mathcal E_2&=\{b\in S_2:L_{12}b\subseteq L_{12},\ bL_{23}\subseteq L_{23}\},\label{eq:orders}\\
 \mathcal E_3&=\{c\in S_3:L_{23}c\subseteq L_{23},\ L_{13}c\subseteq L_{13}\},\notag\\
 K_T&=\{(h_i)\in H(\Af):h_i\widehat L_{ij}h_j^{-1}
       =\widehat L_{ij}\text{ for }ij=12,23,13\}.\label{eq:stabilizer}
\end{align}
\bi{Let \(U_i=\widehat{\mathcal E}_i^\times\), \(U=\prod_iU_i\); let \(\rho_{\mathbf m}\) repeat the \(i\)-th vertex block \(m_i\) times. The common central finite ideles lie in \(K_T\), which is generally not compact.}
{}

\begin{theorem}[\bi{Intrinsic structure and local cancellation}{}]\label{thm:local-main}
\bi{The rational adjoint algebras are \(S_i\), using opposite multiplication for right actions, and the rational centroid is \(F\). Centre-linear rational isotopies are \(x_{ij}\mapsto h_ix_{ij}h_j^{-1}\), uniquely modulo common central scalars. For every positive \(\mathbf m\),}
{}
\begin{equation}\label{eq:local-main}
 \begin{gathered}
 \mathcal E_i(\Amp_{\mathbf m}T)=\Mat_{m_i}(\mathcal E_i),\\
 K_{\Amp_{\mathbf m}T}=U_{\mathbf m}\rho_{\mathbf m}(K_T),\qquad
 \rho_{\mathbf m}(K_T)\cap U_{\mathbf m}=\rho_{\mathbf m}(U),\\
 U_{\mathbf m}=\prod_i\GL_{m_i}(\widehat{\mathcal E}_i).
 \end{gathered}
\end{equation}
\bi{Amplification cancels over \(\Q\) and every \(\Z_p\), preserving a prescribed centre-semilinear action. Compatible integral matrix units reconstruct the tensor from first corners.}
{}
\end{theorem}

\bi{Let \(D=(F\otimes_\Q\Af)^\times\). Write \(F_{A,+}^\times\) for the subgroup of \(F^\times\) positive at every real place where the corresponding simple factor of \(A\) is nonsplit. Put}
{}
\begin{equation}\label{eq:covers}
 X_i=H_i(\Q)\backslash H_i(\Af)/U_i,\quad
 B_i=D/(F_{A,+}^\times\nrd U_i),\quad \nu_i:X_i\twoheadrightarrow B_i.
\end{equation}
\bi{Let \(\Omega\) be the common effective right action of \(K_T/U\) on \(\prod_iX_i\), with norm translation \(\delta:\Omega\to B=\bigoplus_iB_i\). The finite norm configuration includes the maps and their actual coordinate actions:}
{}
\begin{equation}\label{eq:config}
 \calC(T)=\bigl((X_i\xrightarrow{\nu_i}B_i)_{i=1}^3;\
    \Omega\curvearrowright(X_i)_{i=1}^3;\delta\bigr).
\end{equation}

\begin{theorem}[\bi{All rectangular layers}{}]\label{thm:configuration}
\bi{Set \(X_i[1]=X_i\), \(X_i[r]=B_i\) for \(r\ge2\), and \(Y_{\mathbf m}=\prod_iX_i[m_i]\). Retained coordinates have the original action; stabilized coordinates have \(b_i\omega=b_i+m_i\delta_i(\omega)\). There are reconstruction bijections}
{}
\begin{equation}\label{eq:diagram-main}
 \Gen_A(T)\simeq(\prod_iX_i)/\Omega,\qquad
 \Gen_A(\Amp_{\mathbf m}T)\simeq Y_{\mathbf m}/\Omega,
 \quad p_{\mathbf m}(x)_i=
 \begin{cases}x_i,&m_i=1,\\m_i\nu_i(x_i),&m_i\ge2.\end{cases}
\end{equation}
\bi{The displayed maps are actual amplification, include every target class, and commute with further amplification. For any finite family and target orbits \(O_{\mathbf m}\), the complete joint fibre is}
{}
\begin{equation}\label{eq:joint-main}
 \left(\bigcap_{\mathbf m\in\calF}p_{\mathbf m}^{-1}(O_{\mathbf m})\right)/\Omega.
\end{equation}
\end{theorem}

\begin{theorem}[\bi{Three faces and permanent fibres}{}]\label{thm:three-main}
\bi{Choose \(k_i\ge2\), \(k_i\equiv1\pmod{\exp B_i}\), with \(\exp0=1\). The observations \((k_1,1,1)\), \((1,k_2,1)\), \((1,1,k_3)\) have exactly the joint fibres of all proper amplifications. On an exact norm slice put \(G=\ker\delta\) and \(G_i=\Stab_G(x_i)\), using the associated left action. The fibre through \([x]\) is}
{}
\begin{equation}\label{eq:three-main}
 (G_1\cap G_2)\backslash(G_1G_3\cap G_2G_3)/G_3.
\end{equation}
\bi{Universal proper recovery holds exactly when \(G_1G_3\cap G_2G_3=(G_1\cap G_2)G_3\) on every slice and tuple. The least number \(s_{\rm prop}(T)\) of freely chosen proper observations lies in \(\{0,1,2,3,\infty\}\); all five values occur.}
{}
\end{theorem}

\begin{theorem}[\bi{Unmarked classes and actual descent}{}]\label{thm:descent-main}
\bi{The unmarked genus is a finite union of these configurations over a common local-marking atlas, quotiented by finite affine actions of global outer automorphisms. Amplification preserves the atlas. Target comparisons are independent, whereas the source uses one common global identification. For an outer subgroup fixing a marked integral class, a coherent semilinear action exists exactly when the actual arithmetic automorphism extension splits. The splitting of its finite coarse counterpart is insufficient.}
{}
\end{theorem}

\bi{Sections~\ref{sec:intrinsic}--\ref{sec:descent} prove the structural statements; Section~\ref{sec:examples} supplies explicit arithmetic realizations. The configuration determines the coarse diagram within a fixed rational and local type. It does not identify distinct rational formats or local types, nor replace arithmetic automorphism groups. Reconstruction retains the reference lattices and adelic representatives. These distinctions delimit the interfaces for subsequent network gluing and stable classification.}
{}

\section{\bi{Intrinsic arithmetic structure and local cancellation}{}}\label{sec:intrinsic}
\subsection{\bi{Rational adjoints and integral orders}{}}
\begin{lemma}[\bi{Rational isotopies}{}]\label{lem:rational}
\bi{The rational adjoints of \eqref{eq:tensor} are \(S_1,S_2,S_3\), and its centroid is \(F\). Every centre-linear isotopy has the form}
{}
\begin{equation}\label{eq:vertex-map}
 x\mapsto h_1xh_2^{-1},\qquad y\mapsto h_2yh_3^{-1},\qquad
 z\mapsto h_1zh_3^{-1},\qquad h_i\in S_i^\times.
\end{equation}
\bi{The kernel is \(\diag(F^\times)\). A general isotopy is such a map composed with one coefficient automorphism of \(A\). The assertions hold over every completion.}
{}
\end{lemma}
\begin{proof}
\bi{A left adjoint is a pair \((a,b)\) with \((ax)y=b(xy)\). Single-entry matrices with coefficient \(1\) identify the coefficient maps along all columns. Arbitrary entries \(u,v\in A\) then give \(f(uv)=f(u)v\), hence \(f(v)=f(1)v\). Both maps are left multiplication by the same matrix in \(S_1\). The same tests identify the middle adjoint with simultaneous right and left multiplication, and the last with right multiplication, with the opposite-ring convention. A common central action commutes with every matrix unit and coefficient multiplier and is exactly an element of \(F\).}
{}
\bi{An isotopy conjugates these adjoints. For a centre-linear isotopy, Skolem--Noether on each central simple factor supplies inner vertex corrections. The residual edge maps commute with both incident matrix algebras, whose rectangular bimodule commutant is \(F\) by the same test. They are scalars \(c_{12},c_{23},c_{13}\in F^\times\), and \(c_{13}=c_{12}c_{23}\) since every output entry is a product and \(n_2>0\). Vertex scalars \((c_{13},c_{23},1)\) absorb them. The commutant calculation also gives the kernel.}
{}
\bi{For a centre-semilinear isotopy write the simple factors of \(S_i\) as \(\Mat_{n_i d_\alpha}(D_\alpha)\). Its induced automorphism identifies the division algebras and the matrix sizes of permuted factors. Cancelling the common positive \(n_i\) supplies the corresponding isomorphisms between factors of \(A\). Hence the centre action lies in \(\im(\Aut_\Q(A)\to\Aut_\Q(F))\). Remove one coefficient lift and apply the centre-linear result. The proof works identically over \(\Q_p\).}
{}
\end{proof}

\begin{proposition}[\bi{Integral adjoints and the labelled order}{}]\label{prop:integral-orders}
\bi{The rings \(\mathcal E_i\) are intrinsic full unital \(\Z\)-orders and commute with completion. The labelled triangular order}
{}
\begin{equation}\label{eq:triangular}
 \Lambda_T=\begin{pmatrix}
 \mathcal E_1&L_{12}&L_{13}\\0&\mathcal E_2&L_{23}\\0&0&\mathcal E_3
 \end{pmatrix}
\end{equation}
\bi{with its distinguished diagonal idempotents retains exactly the tensor and its isomorphisms. Its rational algebra is not asserted to be semisimple.}
{}
\end{proposition}
\begin{proof}
\bi{Preserving a finite integral basis is an integral endomorphism condition. Clearing denominators in a rational basis of \(S_i\) gives fullness. Closure under addition, multiplication and the identity gives an order. The finite integral linear conditions commute with \(\Z_p\)-completion. Lemma~\ref{lem:rational} gives intrinsicness. The incident actions and product inclusion make \(\Lambda_T\) a ring. A tensor isomorphism conjugates its diagonal adjoints and acts on the off-diagonal corners, giving a labelled ring isomorphism. Taking the off-diagonal corners reverses this construction. The diagonal actions are faithful on the rational edges, so the extension is unique.}
{}
\end{proof}

\bi{All integral gluing also admits a finite presentation. Choose an order \(O\subset A\). A sufficiently divisible vertex scaling \((a^2,a,1)\) puts the edges inside \(M_{ij}=\Mat_{n_i,n_j}(O)\). Choose \(q>0\) with \(qM_{ij}\subset L_{ij}\). Then}
{}
\begin{equation}\label{eq:finite-gluing}
 W_{ij}=L_{ij}/qM_{ij}\subset M_{ij}/qM_{ij},\qquad
 W_{12}W_{23}\subseteq W_{13}.
\end{equation}
\bi{Inverse images recover the original lattices. The finite product condition is equivalent to the integral one because \(qM_{13}\subset L_{13}\). The \(W_{ij}\) are additive \(\Z/q\Z\)-submodules; they need not be \(O/qO\)-modules. The chosen ambient order is only a presentation device; its normalizer cannot replace the actual common stabilizer without proof.}
{}

\subsection{\bi{Adelic reconstruction}{}}
\begin{proposition}[\bi{The genus double quotient}{}]\label{prop:adelic}
\bi{There is a reconstruction bijection}
{}
\begin{equation}\label{eq:adelic}
 \Gen_A(T)\simeq H(\Q)\backslash H(\Af)/K_T,\qquad
 L_{ij}(h)=\Mat_{n_i,n_j}(A)\cap h_i\widehat L_{ij}h_j^{-1}.
\end{equation}
\bi{Two representatives give marked-isomorphic tensors exactly when \(h'=qhk\), with \(q\in H(\Q)\), \(k\in K_T\). Moreover \(U\triangleleft K_T\).}
{}
\end{proposition}
\begin{proof}
\bi{The prescribed local lattices equal the original ones almost everywhere. A positive integer \(a\) bounds them between \(a\widehat L_{ij}\) and \(a^{-1}\widehat L_{ij}\). Chinese remainders on \(a^{-1}L_{ij}/aL_{ij}\) produce the unique lattice with these completions and identify it with the displayed intersection. Product inclusion holds at every prime and therefore globally.}
{}
\bi{Conversely choose a marked rational identification of a genus member. Lemma~\ref{lem:rational} lifts its local isotopies to vertex triples, chosen to be identities almost everywhere; they form \(h\in H(\Af)\). Rational changes give the left action, and changes preserving all completed edges give the right action. The same lemma proves the duplicate criterion in both directions. Finally intrinsicness gives \(k_i\widehat{\mathcal E}_ik_i^{-1}=\widehat{\mathcal E}_i\) for \(k\in K_T\), proving normality.}
{}
\end{proof}

\subsection{\bi{Compatible matrix units and corners}{}}
\begin{definition}\label{def:units}
\bi{A compatible matrix-unit system of type \(\mathbf m\) consists of unital systems \(e^{(i)}_{ab}\) in the integral adjoints. The incident actions commute on each edge and satisfy}
{}
\begin{equation}\label{eq:units-compatibility}
 (ax)y=a(xy),\qquad (xb)y=x(by),\qquad (xy)c=x(yc).
\end{equation}
\end{definition}
\begin{proposition}[\bi{Corner reconstruction}{}]\label{prop:corners}
\bi{For a compatible system on \(Y\), put \(C_{ij}=e^{(i)}_{11}Y_{ij}e^{(j)}_{11}\). These are free compatible lattices and \(\Amp_{\mathbf m}C\simeq Y\). The inverse maps on each edge are}
{}
\begin{equation}\label{eq:corners}
 (x_{ab})\longmapsto\sum_{a,b}e^{(i)}_{a1}x_{ab}e^{(j)}_{1b},
 \qquad y\longmapsto(e^{(i)}_{1a}ye^{(j)}_{b1})_{a,b}.
\end{equation}
\bi{Unit-preserving isomorphisms are exactly expansions of corner isomorphisms.}
{}
\bi{These corners are full lattices in the induced rational corner bimodules. Here amplification means the block construction on their bilinear composition; it does not assert that arbitrary corners retain the original coefficient presentation by \(A\). Standard amplification corners do retain that presentation.}
{}
\end{proposition}
\begin{proof}
\bi{A corner is an idempotent image of a free \(\Z\)-module, hence a free direct summand. Matrix-unit identities give the inverse maps. In the product of expansions, \(e^{(2)}_{1b}e^{(2)}_{c1}=\delta_{bc}e^{(2)}_{11}\) yields matrix composition. A unit-preserving map is determined by the first corner, while every corner map expands compatibly. This proves full faithfulness as well as reconstruction of the decorated groupoids.}
{}
\bi{For completeness, the rational corners admit a common coefficient presentation, although its coefficient algebra may change. Write \(A=\prod_\alpha\Mat_{d_\alpha}(D_\alpha)\), and let the original vertex sizes of \(Y\) be \(N_i\). Put \(r_i=N_i/m_i\) and choose \(c\in\Q_{>0}\) with \(r_1\Z+r_2\Z+r_3\Z=c\Z\). The equivalent idempotents in each matrix-unit system show that \(r_id_\alpha\) is a positive integer. Thus \(cd_\alpha=\gcd_i(r_id_\alpha)\) and \(n'_i=r_i/c\) are positive integers. With}
{}
\begin{equation}\label{eq:corner-coefficient}
 A'=\prod_\alpha\Mat_{cd_\alpha}(D_\alpha),\qquad
 C_{ij,\Q}\simeq\Mat_{n'_i,n'_j}(A').
\end{equation}
\bi{Choose a \(D_\alpha\)-basis at each first-corner vertex. The induced identifications on all incident Hom spaces give the displayed identifications simultaneously and preserve composition. Hence the corners are themselves integral composition tensors in the sense of Definition~\ref{def:tensor}, after this possible change of coefficient presentation.}
{}
\end{proof}

\begin{lemma}[\bi{Semilocal matrix units}{}]\label{lem:semilocal}
\bi{Let \(R\) be semilocal and \(r\ge1\) an integer. If a finitely generated projective right \(R\)-module \(P\) satisfies \(P^{\oplus r}\simeq R^{\oplus r}\), then \(P\simeq R\). Every unital \(r\)-by-\(r\) matrix-unit system in \(\Mat_r(R)\) is conjugate to the standard one by \(\GL_r(R)\).}
{}
\end{lemma}
\begin{proof}
\bi{For \(J=\rad R\), cancellation of semisimple multiplicities gives \(P/PJ\simeq R/J\). Lift a generator to obtain \(R\to P\). Nakayama makes it surjective, and projectivity splits it. The complement has zero reduction modulo \(J\) and is zero by Nakayama. For matrix units \(f_{ab}\), set \(P=f_{11}R^r\), so \(R^r\simeq P^{\oplus r}\). An isomorphism \(u:R\to P\) gives the invertible map \(V(x_1,\ldots,x_r)=\sum_af_{a1}u(x_a)\), satisfying \(f_{ab}=Ve_{ab}V^{-1}\).}
{}
\end{proof}

\begin{proof}[\bi{Proof of Theorem~\ref{thm:local-main}}{}]
\bi{An amplified adjoint is a rational block matrix. Apply it to edge elements with only one nonzero block. Preservation of both incident lattices is equivalent to every block belonging to \(\mathcal E_i\), proving the order formula with the actual output lattice.}
{}
\bi{An amplified local isomorphism transports the standard units. A finite \(\Z_p\)-order is semilocal; Lemma~\ref{lem:semilocal} normalizes the transported systems by \(\GL_{m_i}(\mathcal E_{i,p})\). Each correction preserves both incident lattices, and opposite endpoint actions commute. Thus the corrections are simultaneous tensor corrections. Proposition~\ref{prop:corners} now restricts to the original local isomorphism. Corrections are centre-linear and retain the given semilinear action. The rational argument uses semisimplicity.}
{}
\bi{For \(g\in K_{\Amp_{\mathbf m}T,p}\), this normalization makes \(u^{-1}g\) centralize the standard units, so its vertex matrices are repeated blocks \(\rho_{\mathbf m}(k)\). Corner restriction gives \(k\in K_{T,p}\). Conversely both factors preserve the amplified tensor. Almost everywhere \(g\) is an integral amplified unit: take \(u=g\), \(k=1\) there. Thus the local factors assemble adelically. Testing a repeated block and its inverse entrywise gives the intersection formula. Normality gives}
{}
\begin{equation}\label{eq:stabilizer-quotient}
 K_{\Amp_{\mathbf m}T}/U_{\mathbf m}\simeq K_T/U.
\end{equation}
\bi{Projectivity was used only for the idempotent-corner module in Lemma~\ref{lem:semilocal}; no edge projectivity was assumed.}
{}
\end{proof}

\section{\bi{A finite configuration for all rectangular amplifications}{}}\label{sec:configuration}

\subsection{\bi{The classical norm input and its precise boundary}{}}
\bi{Each \(U_i=\widehat{\mathcal E}_i^\times\) is compact open. Classical lattice finiteness gives finiteness of the class set \(X_i\); it classifies locally free rank-one right \(\mathcal E_i\)-modules, regardless of whether the tensor's edge lattices are projective \cite{Borel,Jacobinski,Yu}. Finite-local reduced norms are surjective, so \(\nu_i\) in \eqref{eq:covers} is onto and \(B_i\) is finite. Hasse--Schilling--Maass identifies the rational norm image with \(F_{A,+}^\times\); the real positivity conditions remain in every matrix rank.}
{}

\begin{lemma}[\bi{Stable norm classification}{}]\label{lem:stable-norm}
\bi{For \(r\ge2\), reduced norm gives a bijection}
{}
\begin{equation}\label{eq:stable-norm}
 \GL_r(S_i)\backslash\GL_r(S_i\otimes_\Q\Af)/
       \GL_r(\widehat{\mathcal E}_i)\simeq B_i.
\end{equation}
\bi{It also does so at \(r=1\) when \(S_i\) has no totally definite quaternion division factor. The absence of that exception is sufficient, not necessary for a particular order's norm map to be bijective.}
{}
\end{lemma}
\begin{proof}
\bi{A semilocal ring has stable range one. Reduction of a unimodular row modulo the Jacobson radical permits elementary column additions producing a unit pivot in the semisimple quotient. Lift the pivot, clear the remaining entries and continue inductively. Thus invertible matrices are products of elementary matrices and diagonal units. The former have reduced norm one, giving}
{}
\begin{equation}\label{eq:norm-stability}
 \nrd\GL_r(\mathcal E_{i,p})=\nrd(\mathcal E_{i,p}^\times)
 \quad(r\ge1).
\end{equation}
\bi{The reverse inclusion is the diagonal embedding. The same argument over the rational semisimple ring shows that its rational norm image is independent of matrix rank. This is the usual semilocal norm-stability argument \cite[Lemma 8, arXiv v1]{Yu}.}
{}

\bi{Write a simple factor of \(S_i\) as \(\Mat_t(C)\), where \(C\) has degree \(d\) over a number field \(K\). Apart from the degree-one field case, its norm-one group is simply connected and absolutely almost simple. At infinity it is a group \(\SL_{td}(\mathbb C)\), \(\SL_{td}(\mathbb R)\), or \(\SL_{td/2}(\mathbb H)\). The last is compact only for \(td/2=1\). The only nontrivial factor compact at every infinite place is therefore a totally definite quaternion division algebra. Multiplication of the matrix size by \(r\ge2\) removes this exception. Strong approximation away from the infinite places applies in precisely the indicated cases \cite{Platonov,PlatonovAddendum,Yu}.}
{}

\bi{For injectivity let \(s,t\) have the same class in \(B_i\). Norm equality supplies a rational matrix \(a\) and \(u\in\GL_r(\widehat{\mathcal E}_i)\) such that \(t'=a^{-1}tu^{-1}\) has the same norm as \(s\). Let \(G^1\) be the norm-one group and \(W^1=G^1(\Af)\cap\GL_r(\widehat{\mathcal E}_i)\). Density of \(G^1(\Q)\) gives \(c\in G^1(\Q)\) with \(t's^{-1}\in c\,sW^1s^{-1}\), so \(t'=csv\) for \(v\in W^1\). Therefore \(s,t\) represent the same double coset. Finite-local norm surjectivity gives surjectivity.}
{}
\end{proof}

\bi{This lemma is a classical input, not a new cancellation result. In particular, triviality of only the principal stable fibre is weaker than injectivity on all norm fibres; this distinction is explicit in \cite{SmertnigVoight}. We never discard an unstable \(X_i\) merely because a stable norm quotient is available.}
{}

\subsection{\bi{The common action and the full diagram}{}}
\bi{Normality \(U\triangleleft K_T\) gives right actions \([h_i]k=[h_ik_i]\) on the finite sets \(X_i\). Let \(\Omega\) be their simultaneous effective quotient. Reduced norm yields}
{}
\begin{equation}\label{eq:delta}
 \nu_i(x_i\omega)=\nu_i(x_i)+\delta_i(\omega),\qquad
 \delta:\Omega\longrightarrow B=\bigoplus_iB_i,\quad
 N=\im\delta,\quad G=\ker\delta .
\end{equation}
\bi{The translation descends because an element acting trivially on a nonempty \(X_i\) has zero norm translation. Thus \eqref{eq:config} retains actual covers and their coupled actions, not just abstract group types or cardinalities.}
{}

\begin{proof}[\bi{Proof of Theorem~\ref{thm:configuration}}{}]
\bi{Quotient the double quotient \eqref{eq:adelic} first by \(U\). The intermediate set is \(\prod_iX_i\); the residual action of \(K_T/U\) has effective quotient \(\Omega\). This gives the first bijection. At format \(\mathbf m\), first quotient by \(U_{\mathbf m}\). The \(i\)-th vertex class set is \(X_i\) for \(m_i=1\) and \(B_i\) for \(m_i\ge2\), by Lemma~\ref{lem:stable-norm}. Formula \eqref{eq:stabilizer-quotient} identifies the residual group with the same \(K_T/U\). A repeated block has norm \(\nrd(k_i)^{m_i}\), so its action is \(b_i\mapsto b_i+m_i\delta_i(\omega)\). Elements trivial in the original action have \(\delta=0\) and remain trivial at every layer. Hence the same \(\Omega\) acts at every layer, possibly ineffectively, and gives the second bijection.}
{}

\bi{Repeating an actual source representative \(h_i\) gives \(m_i\nu_i([h_i])\) after stabilization. This proves that \(p_{\mathbf m}\) is the true amplification map. Conversely any tuple in \(Y_{\mathbf m}\) can be lifted to adelic matrices, and \eqref{eq:adelic} reconstructs a target tensor. There is no requirement that it lift to the original \(X\) through \(p_{\mathbf m}\). Thus target classes outside the source image are included.}
{}

\bi{A source class realizes a target profile precisely when any of its representatives lies in every \(p_{\mathbf m}^{-1}(O_{\mathbf m})\). This intersection is \(\Omega\)-stable; quotienting it gives exactly \eqref{eq:joint-main}. An empty intersection is an impossible profile. A nonempty fibre is a singleton precisely when \(\Omega\) acts transitively on that intersection.}
{}
\end{proof}

\begin{proposition}[\bi{Composition and change of reference}{}]\label{prop:naturality}
\bi{For a further multiplicity \(\mathbf r\), the transition \(Y_{\mathbf m}\to Y_{\mathbf m\mathbf r}\), with coordinatewise multiplication of indices, is}
{}
\begin{equation}\label{eq:transitions}
 y_i\longmapsto
 \begin{cases}
 y_i,&m_i=r_i=1,\\
 r_i\nu_i(y_i),&m_i=1,\ r_i\ge2,\\
 r_iy_i,&m_i\ge2.
 \end{cases}
\end{equation}
\bi{These maps are equivariant and compose exactly. A change of reference within the marked local type changes the configuration by conjugacy of its actions and affine rebasing of its norm covers.}
{}
\end{proposition}
\begin{proof}
\bi{Each of the three cases changes the action weight from \(m_i\delta_i\) to \(m_ir_i\delta_i\). Substitution proves equivariance and the composition law, including coordinates already stabilized. The effective group of the new layer is \(\Omega/\ker(\Omega\curvearrowright Y_{\mathbf m})\); its translation is the well-defined map \([\omega]\mapsto P_{\mathbf m}\delta(\omega)\). Further stabilization can only enlarge this action kernel.}
{}
\bi{If \(\widehat T'=g\widehat T\), then \(U'_i=g_iU_ig_i^{-1}\), \(K_{T'}=gK_Tg^{-1}\), and the norm unit groups are unchanged. The bijection \([h]\mapsto[h g_i^{-1}]\) conjugates the actions and sends \(\nu_i\) to \(\nu_i-[\nrd g_i]\). At format \(\mathbf m\) the shift is \(-m_i[\nrd g_i]\). These changes commute with \eqref{eq:transitions}. Different choices of local comparison differ by the already-quotiented common stabilizer, so the coarse diagram is independent of them.}
{}
\end{proof}

\subsection{\bi{Exact norm fibres and abelian degeneration}{}}
\bi{Let \(P_{\mathbf m}:B\to B\) multiply coordinate \(i\) by \(m_i\). Apply \(\nu_i\) to retained coordinates and the identity to stabilized ones, obtaining surjections}
{}
\begin{equation}\label{eq:norm-projections}
 q:X/\Omega\to B/N,\qquad
 q_{\mathbf m}:Y_{\mathbf m}/\Omega\to B/P_{\mathbf m}N.
\end{equation}

\begin{proposition}[\bi{Norm-fibre formula}{}]\label{prop:norm-fibres}
\bi{For every \(b=(b_i)\in B\),}
{}
\begin{align}
 q^{-1}(b+N)&\simeq\left(\prod_i\nu_i^{-1}(b_i)\right)/G,\label{eq:norm-fibre}\\
 q_{\mathbf m}^{-1}(b+P_{\mathbf m}N)
 &\simeq
 \left(\prod_{i:m_i=1}\nu_i^{-1}(b_i)\right)/\ker(P_{\mathbf m}\delta).
 \label{eq:target-norm-fibre}
\end{align}
\bi{Stabilized coordinates in the second formula are fixed at \(b_i\); an empty retained product is a singleton.}
{}
\end{proposition}
\begin{proof}
\bi{The translation image \(N\) moves every orbit over \(b+N\) to exact norm \(b\). Two representatives of that exact norm are equivalent precisely under \(\ker\delta\). At the amplified layer the translation image is \(P_{\mathbf m}N\) and its zero-translation subgroup is \(\ker(P_{\mathbf m}\delta)\). The same argument gives the second formula.}
{}
\end{proof}

\begin{corollary}[\bi{Exact criterion for full abelianization}{}]\label{cor:abelian}
\bi{The following are equivalent: \(q\) is bijective; \(G\) is transitive on \(\prod_i\nu_i^{-1}(b_i)\) for every \(b\in B\); and the entire marked diagram, including the identity layer, is identified by norms with}
{}
\begin{equation}\label{eq:abelian-diagram}
 B/N\longrightarrow B/P_{\mathbf m}N,\qquad
 b+N\longmapsto P_{\mathbf m}b+P_{\mathbf m}N.
\end{equation}
\end{corollary}
\begin{proof}
\bi{The first equivalence follows from \eqref{eq:norm-fibre}. Under transitivity, extend two tuples in any retained product of \eqref{eq:target-norm-fibre} by arbitrary elements of the omitted norm fibres. An element of \(G\) relates the extended tuples, and \(G\subseteq\ker(P_{\mathbf m}\delta)\). Thus every \(q_{\mathbf m}\) is injective, hence bijective. Compatibility gives \eqref{eq:abelian-diagram}. Conversely the full diagram contains the identity layer.}
{}
\end{proof}

\bi{For commutative finite étale \(A\), every \(\nu_i\) is bijective; the configuration becomes the determinant configuration \(\calD(T)=(B_1,B_2,B_3;N\subset B)\). Effectivity identifies \(\Omega\) with its translation image \(N\). In general noncommutative rank one, this replacement is licensed exactly by Corollary~\ref{cor:abelian}, not by the mere existence of reduced norms.}
{}

\begin{corollary}[\bi{Joint kernels and uniform coprime observations}{}]\label{cor:uniform}
\bi{In the abelian situation, every nonempty joint fibre for a finite family is a torsor for}
{}
\begin{equation}\label{eq:joint-kernel}
 J_{\calF}=\left(\bigcap_{\mathbf m\in\calF}
       \left(N+\bigoplus_iB_i[m_i]\right)\right)/N.
\end{equation}
\bi{For a nonempty finite family of uniform multiplicities \(k\ge2\) with gcd \(g\), the joint kernel on \(B/N\) is \((N+B[g])/N\). Without abelianization, two coprime proper uniform observations recover exactly \(B/N\), and their source fibres are \eqref{eq:norm-fibre}.}
{}
\end{corollary}
\begin{proof}
\bi{The condition \(P_{\mathbf m}b\in P_{\mathbf m}N\) is equivalent to
\(b\in N+\ker P_{\mathbf m}\), giving \eqref{eq:joint-kernel}. On each primary component, the subgroups \(B[k]\) form a chain; intersecting \(N+B[k]\) therefore selects the least valuation, which is that of \(g\). Uniform proper amplification stabilizes every coordinate and factors through \(q\). For \(g=1\) its joint norm kernel is zero; classes in a single \(q\)-fibre still have identical uniform observations.}
{}
\end{proof}

\section{\bi{Three-face recovery and permanent fibres}{}}\label{sec:recovery}

\subsection{\bi{Three observations with maximal information}{}}
\bi{An observation is a prescribed rectangular amplification. It is proper if its multiplicity is not \((1,1,1)\). Two observations carry the same information on the source if they induce the same equivalence relation there; their target sets need not be isomorphic. This distinction is essential below.}
{}

\bi{Write \(e_i=\exp B_i\), with exponent one for the trivial group. Choose \(k_i\ge2\) with \(k_i\equiv1\pmod{e_i}\). The three actual amplifications with multiplicities \((k_1,1,1),(1,k_2,1),(1,1,k_3)\) then have normalized representative maps}
{}
\begin{equation}\label{eq:faces}
 F_i:X_1\times X_2\times X_3\longrightarrow
 X_1\times\cdots\times B_i\times\cdots\times X_3,
 \qquad x_i\longmapsto\nu_i(x_i),
\end{equation}
\bi{with the other coordinates unchanged. On the new coordinate the action is translation by \(\delta_i\); the congruence on \(k_i\) makes this the true target action.}
{}

\begin{proposition}[\bi{Dominance of the three faces}{}]\label{prop:faces}
\bi{If \(m_i\ge2\), then \(p_{\mathbf m}\) factors equivariantly through \(F_i\). Consequently the three faces jointly induce exactly the same source equivalence relation as all proper rectangular amplifications.}
{}
\end{proposition}
\begin{proof}
\bi{On the \(i\)-th coordinate of the face target use multiplication by \(m_i\). On another coordinate use the identity if \(m_j=1\), and \(m_j\nu_j\) otherwise. These rules send the face action to the weighted target action and their composite with \(F_i\) is \(p_{\mathbf m}\). Every proper multiplicity has at least one coordinate at least two. Thus equality of all three face observations implies equality of every proper observation. The reverse implication holds because the chosen faces are themselves proper observations.}
{}
\end{proof}

\bi{The factor just constructed is a map of information. It is not asserted to be a further actual amplification from the chosen face: such an assertion would require the relevant divisibility of matrix sizes. In particular, no condition \(k_i\mid m_i\) was used.}
{}

\subsection{\bi{The complete permanent fibre}{}}
\bi{Fix an exact norm tuple \(b\in B\), put \(Z_i=\nu_i^{-1}(b_i)\), and choose \(x=(x_1,x_2,x_3)\in\prod_i Z_i\). Let \(G=\ker\delta\). For the following orbit calculation use the equivalent left action \(g\cdot x=xg^{-1}\), and write \(G_i=\Stab_G(x_i)\). These stabilizers concern the common zero-translation group, not three independently chosen groups.}
{}

\begin{theorem}[\bi{Permanent-fibre formula}{}]\label{thm:permanent}
\bi{The fibre of the three faces through the class of \(x\), and hence the fibre of all proper observations, is naturally the orbit set}
{}
\begin{equation}\label{eq:permanent-fibre}
 (G_1\cap G_2)\backslash(G_1G_3\cap G_2G_3)/G_3.
\end{equation}
\bi{The middle set need not be a subgroup. The notation means its orbits under the indicated commuting left and right subgroup actions. This fibre is a singleton if and only if}
{}
\begin{equation}\label{eq:intersection-product}
 G_1G_3\cap G_2G_3=(G_1\cap G_2)G_3.
\end{equation}
\bi{All proper observations recover the entire marked genus exactly when this equality holds for every exact norm tuple and every representative tuple above it.}
{}
\end{theorem}
\begin{proof}
\bi{Each normalized face remembers the norm coset \(b+N\). Move a candidate source class into exact norm \(b\), using \(\Omega\). Any witness between two such face representatives must have zero translation in every coordinate, so belongs to \(G\). Matching the third face permits a common \(G\)-move that makes the first two coordinates equal to \((x_1,x_2)\). The remaining tuple is \((x_1,x_2,z_3)\). It matches the second face precisely when \(z_3\in G_1x_3\), and the first precisely when \(z_3\in G_2x_3\). Two such tuples are equivalent exactly under \(G_1\cap G_2\).}
{}

\bi{The map \(gG_3\mapsto gx_3\) identifies \((G_1G_3\cap G_2G_3)/G_3\) with \(G_1x_3\cap G_2x_3\). It is equivariant for \(G_1\cap G_2\), proving \eqref{eq:permanent-fibre}. The identity coset is present. It is the only double orbit exactly when every element of the intersection belongs to \((G_1\cap G_2)G_3\). The reverse containment always holds, proving \eqref{eq:intersection-product}. Proposition~\ref{prop:faces} identifies this with the full proper-observation fibre.}
{}
\end{proof}

\bi{This proves permanent invisibility, rather than failure of a bounded list of experiments. Once two distinct classes belong to one nontrivial fibre in \eqref{eq:permanent-fibre}, no choice of positive rectangular multiplicities other than the identity can separate them.}
{}

\subsection{\bi{The minimum number of freely chosen observations}{}}
\begin{definition}\label{def:min-observations}
\bi{Let \(s_{\mathrm{prop}}(T)\) be the minimum cardinality of a finite family of proper rectangular amplifications whose joint map is injective on the marked genus. Set it to \(\infty\) if no such family exists. The empty family is allowed and separates precisely a singleton genus.}
{}
\end{definition}

\begin{proposition}[\bi{Exact reduction to subsets of the three faces}{}]\label{prop:minimum}
\bi{The number \(s_{\mathrm{prop}}(T)\) is the minimum size of a separating subset of the three normalized faces, or \(\infty\) if the three do not separate. Therefore}
{}
\begin{equation}\label{eq:minimum-spectrum}
 s_{\mathrm{prop}}(T)\in\{0,1,2,3,\infty\}.
\end{equation}
\bi{All five values occur for arithmetic composition tensors, as established in Section~\ref{sec:examples}.}
{}
\end{proposition}
\begin{proof}
\bi{Replace each observation in any separating family by a face through which it factors, using Proposition~\ref{prop:faces}. Information only increases. Remove repeated faces. This produces a separating subset of at most the original cardinality. Conversely each chosen face is a proper actual amplification. The minima agree.}
{}
\end{proof}

\bi{For checking minimality, the following local orbit formulas are useful. Over a fixed norm tuple, the fibre of just \(F_i\), after fixing \(x_j,x_k\), is \((G_j\cap G_k)\backslash Z_i\). The fibre of \(F_i,F_j\), through a tuple \(x\) and with \(\{i,j,k\}=\{1,2,3\}\), is}
{}
\begin{equation}\label{eq:two-face-fibre}
 (G_j\cap G_k)\backslash G_k/(G_i\cap G_k).
\end{equation}
\bi{Indeed fix the \((j,k)\)-pair using the first face; the second restricts the remaining coordinate to \(G_kx_i\). Thus these two faces separate the fibre through \(x\) exactly when}
{}
\begin{equation}\label{eq:two-face-criterion}
 G_k=(G_j\cap G_k)(G_i\cap G_k).
\end{equation}
\bi{These are tests at all relevant tuples; testing a single orbit does not certify injectivity on the whole genus.}
{}

\bi{The freedom to choose observations is part of Proposition~\ref{prop:minimum}. It does not claim that an externally prescribed family has an equivalent subfamily of size at most three. Replacing an observation by a more informative face may leave that family. For a prescribed family the exact answer remains the intersection formula \eqref{eq:joint-main}.}
{}

\begin{proposition}[\bi{Finite information types}{}]\label{prop:finite-types}
\bi{For a fixed configuration, the information carried by a rectangular amplification depends only on whether each \(m_i\) equals one, and, otherwise, on \(m_i\bmod e_i\). Hence at most \(\prod_i(1+e_i)\) representative information types suffice, including the identity. The symbol for an unamplified coordinate must remain distinct from the residue class one of a stabilized coordinate.}
{}
\end{proposition}
\begin{proof}
\bi{Both \(p_{\mathbf m}\) and the target action in \eqref{eq:diagram-main} have precisely this dependence. Coordinate multiplication gives a finite monoid with a new identity symbol and the multiplicative residue monoid modulo \(e_i\). This records information equivalence, not equality of rational tensor formats or a bound on the matrix sizes of all targets.}
{}
\end{proof}

\section{\bi{Unmarked classes and coherent arithmetic descent}{}}\label{sec:descent}

\subsection{\bi{One common local-marking atlas}{}}
\bi{Let \(\Gamma\) be the image of \(\Aut_\Q(A)\) in \(\Aut_\Q(F)\). Define \(\Gamma_p\) similarly over \(\Q_p\), and let \(\Pi_{T,p}\subseteq\Gamma_p\) preserve the marked local class of \(T_p\). Coefficient lifts of centre actions need not be chosen multiplicatively; different lifts differ by inner automorphisms absorbed by vertex transformations. The local-marking atlas is}
{}
\begin{equation}\label{eq:atlas}
 W_T=\prod_p\Gamma_p/\Pi_{T,p}.
\end{equation}
\bi{At almost all primes the lattices have the standard maximal model. A coefficient automorphism takes a maximal order to a conjugate maximal order, and the corresponding standard rectangular lattices are simultaneously conjugate. Thus \(\Pi_{T,p}=\Gamma_p\) there and \(W_T\) is finite. Every point \(w\) is realized by a global tensor \(T_w\): apply its local coefficient twists and patch the three lattices using Proposition~\ref{prop:adelic}. Product inclusion is preserved.}
{}

\begin{proposition}[\bi{Atlas invariance}{}]\label{prop:atlas}
\bi{Marked local types inside the unmarked genus are indexed by \(W_T\). The global group \(\Gamma\) acts diagonally on the atlas. Every positive rectangular amplification identifies \(W_T\) with \(W_{\Amp_{\mathbf m}T}\), with the same \(\Gamma\)-action.}
{}
\end{proposition}
\begin{proof}
\bi{Two coefficient twists give the same marked local type precisely when their centre actions lie in the same stabilizer coset. This also gives the global action. A prescribed local centre action preserves the amplified marked class if and only if it preserves the original class, by Theorem~\ref{thm:local-main}. Hence all local stabilizers and their coset spaces are unchanged.}
{}
\end{proof}

\subsection{\bi{The affine action on a component}{}}
\bi{Fix an atlas-orbit representative \(w\), put \(\Gamma_w=\Stab_\Gamma(w)\), and form \(\calC(T_w)\). Suppress \(w\) temporarily. For \(\sigma\in\Gamma_w\), choose a rational coefficient lift \(\tau_\sigma\) and \(a_\sigma\in H(\Af)\) such that}
{}
\begin{equation}\label{eq:atlas-comparison}
 \tau_\sigma(\widehat T_w)=a_\sigma\widehat T_w,
 \qquad F_\sigma([h_i])=[\tau_\sigma(h_i)a_{\sigma,i}].
\end{equation}
\bi{Use identity choices for \(\sigma=1\). Intrinsic adjoints give \(\tau_\sigma(U_i)=a_{\sigma,i}U_i a_{\sigma,i}^{-1}\), so \(F_\sigma\) is well defined. Its norm action is affine:}
{}
\begin{equation}\label{eq:affine-norm}
 \nu_i(F_\sigma x_i)=\sigma_*\nu_i(x_i)+c_{\sigma,i},
 \qquad c_{\sigma,i}=[\nrd(a_{\sigma,i})]\in B_i.
\end{equation}
\bi{The map \(\sigma_*\) preserves the norm-unit denominator and real positivity subgroup. In general \(c_\sigma\ne0\), and one cannot simply discard it.}
{}

\bi{In this subsection regard the common right actions as permutations with ordinary function composition, with image \(\Omega_{\mathrm{perm}}\). Choose \(b_{\sigma,\tau}\in A^\times\) implementing \(\tau_\sigma\tau_\tau=\Ad(b_{\sigma,\tau})\tau_{\sigma\tau}\), and use its simultaneous scalar-matrix embedding in \(H(\Q)\) below. Then}
{}
\begin{equation}\label{eq:affine-defect}
 k_{\sigma,\tau}=a_{\sigma\tau}^{-1}b_{\sigma,\tau}^{-1}
           \tau_\sigma(a_\tau)a_\sigma\in K_T,
 \qquad F_\sigma F_\tau=R_{k_{\sigma,\tau}}F_{\sigma\tau}.
\end{equation}
\bi{Membership follows by comparing the two expressions for \(\tau_\sigma\tau_\tau(\widehat T_w)\); the permutation identity follows by removing its rational left factor. Moreover \(F_\sigma\) normalizes \(\Omega_{\mathrm{perm}}\), sending a right multiplier \(k\) to \(a_\sigma^{-1}\tau_\sigma(k)a_\sigma\in K_T\). Hence there is a finite labelled extension}
{}
\begin{equation}\label{eq:finite-extension}
 1\longrightarrow\Omega_{\mathrm{perm}}\longrightarrow
 \widehat\Omega_w\longrightarrow\Gamma_w\longrightarrow1,
 \qquad
 \widehat\Omega_w=\{(R F_\sigma,\sigma):R\in\Omega_{\mathrm{perm}}\}.
\end{equation}
\bi{Let \(\mathscr A_w\) be its effective image in \(\prod_i\Sym(X_i)\). The label map need not descend to this effective image. Neither group is the actual arithmetic automorphism group.}
{}

\begin{proposition}[\bi{Affine amplification and unmarked fibres}{}]\label{prop:affine}
\bi{Every \(f\in\mathscr A_w\) induces a unique affine map \(b_i\mapsto\ell_{f,i}b_i+c_{f,i}\) on each norm cover. On a stabilized coordinate at format \(\mathbf m\), use}
{}
\begin{equation}\label{eq:amplified-affine}
 b_i\longmapsto\ell_{f,i}b_i+m_i c_{f,i},
\end{equation}
\bi{retaining the original action for \(m_i=1\). These are genuine actions, all amplification maps are equivariant, and}
{}
\begin{equation}\label{eq:unmarked-classification}
 \Gen(T)\simeq\coprod_{w\in\Gamma\backslash W_T}X_w/\mathscr A_w,
 \qquad
 \Gen(\Amp_{\mathbf m}T)\simeq
 \coprod_{w\in\Gamma\backslash W_T}Y_{w,\mathbf m}/\mathscr A_w.
\end{equation}
\bi{For target orbits in a common atlas component, the complete source fibre is}
{}
\begin{equation}\label{eq:unmarked-fibre}
 \left(\bigcap_{\mathbf m\in\calF}p_{\mathbf m}^{-1}(O_{\mathbf m})\right)/\mathscr A_w.
\end{equation}
\bi{A profile in different atlas orbits is impossible. Each target has its own witness; the source quotient uses one common global identification.}
{}
\end{proposition}
\begin{proof}
\bi{Surjectivity of \(\nu_i\) makes the affine norm action depend only on the actual permutation. Ordinary composition gives \(\ell_{fg}=\ell_f\ell_g\), \(c_{fg}=\ell_fc_g+c_f\). Since multiplication by \(m_i\) commutes with \(\ell_{f,i}\), the same identities hold after replacing \(c_{f,i}\) by \(m_ic_{f,i}\). This proves the action law and equivariance.}
{}
\bi{A rational unmarked isomorphism has one centre action in \(\Gamma\). Use it first to select an atlas-orbit representative; the remaining choices lie in \(\Gamma_w\). On that component, \eqref{eq:atlas-comparison} and the marked common action account for every isomorphism. Atlas invariance supplies the same classification in all formats. Independent membership in the target orbits gives \eqref{eq:unmarked-fibre}, including target classes outside the source image.}
{}
\end{proof}

\bi{Changing local comparisons conjugates the finite actions and rebases affine origins, without changing quotient sets or their maps. Taking \(k_i\equiv1\) modulo the exponents of all \(B_{w,i}\) over the finite atlas proves the same three-face information theorem for unmarked classes. Here the finite affine group controls the fibre. The marked double-orbit formula cannot be transferred without its exact norm-slice hypotheses.}
{}

\subsection{\bi{Arithmetic arrows and exact norm slices}{}}
\bi{Finite orbit sets forget automorphisms and comparison arrows. To retain them, use objects \(h\in H(\Af)\) and represent an arrow from \(h\) to \(h'\) by}
{}
\begin{equation}\label{eq:arithmetic-arrows}
 (q,k)\in H(\Q)\times K_T,\quad h'=qhk,
 \qquad(q,k)\sim(zq,kz^{-1})\quad(z\in F^\times).
\end{equation}
\bi{The scalar is common to all vertices. The pair induces the rational vertex isotopy \(q\), whose kernel is exactly this common rational centre. Composition multiplies rational factors in their usual order and right stabilizer factors in the opposite order. Proposition~\ref{prop:adelic} identifies this groupoid with the marked integral tensor groupoid. In particular}
{}
\begin{equation}\label{eq:actual-aut}
 \Aut_A(T(h))\simeq
 \bigl(H(\Q)\cap hK_T h^{-1}\bigr)/F^\times.
\end{equation}

\bi{An exact norm-slice description remains available in unstable rank one. Put \(S=\ker(\nrd:H\to\operatorname{Res}_{F/\Q}\mathbb G_m^3)\), \(K^1=K_T\cap S(\Af)\), \(\Lambda=\nrd H(\Q)\), and \(\Delta=\nrd K_T\). For a lift \(h\) of an exact norm tuple \(d\in D^3\), set}
{}
\begin{equation}\label{eq:norm-slice}
 J_h=hK^1h^{-1},\quad
 \mathscr D_h=S(\Q)\backslash S(\Af)/J_h,
 \qquad E=\Lambda\cap\Delta.
\end{equation}
\bi{For \(e\in E\), choose \(q_e\in H(\Q)\) of norm \(e\) and \(k_e\in K_T\) of norm \(e^{-1}\). Then}
{}
\begin{equation}\label{eq:slice-action}
 e:[s]\longmapsto[q_e s h k_e h^{-1}]
\end{equation}
\bi{is a well-defined action, independent of these lifts. Its orbit set is the coarse fibre over the image of \(d\) in \(D^3/(\Lambda\Delta)\).}
{}
\begin{proof}
\bi{Changing \(q_e\) gives a rational norm-one factor; changing \(k_e\) gives a \(K^1\)-factor, which becomes a right factor in \(J_h\). Normality makes the formula well defined on the double quotient. Products of choices for \(e,f\) differ from the choice for \(ef\) by the same kinds of factors, proving the group law. Every class whose norm lies in \(d\Lambda\Delta\) has a representative \(sh\) of exact norm \(d\). Two such representatives are equivalent precisely when \(qshk=s'h\) and \(\nrd q\,\nrd k=1\), which gives the displayed action.}
{}
\end{proof}
\bi{Before taking coarse classes the responsible extension is}
{}
\begin{equation}\label{eq:actual-slice-extension}
 \begin{gathered}
 \mathcal P=\{(q,k)\in H(\Q)\times K_T^{\mathrm{op}}:
                     \nrd q\,\nrd k=1\},\\
 1\longrightarrow S(\Q)\times(K^1)^{\mathrm{op}}
 \longrightarrow\mathcal P\xrightarrow{\ (q,k)\mapsto\nrd q\ }E
 \longrightarrow1.
 \end{gathered}
\end{equation}
\bi{For actual tensor arrows quotient by the central pairs \((z,z^{-1})\). The right-hand group becomes \(E/\nrd(F^\times)\), using the simultaneous vertex embedding; the norm of a scalar in each simple vertex factor is its corresponding degree power. The kernel is quotiented by its intersection with the central pairs. This arithmetic extension is distinct from \eqref{eq:finite-extension}.}
{}

\subsection{\bi{Coherent semilinear actions}{}}
\bi{Fix an integral tensor \(X\) and \(\Gamma_0\le\Gamma\) whose elements fix its marked integral class, a stronger condition than fixing its local atlas point. Let \(\widetilde{\Aut}_{\Gamma_0}(X)\) consist of integral tensor automorphisms with centre action in \(\Gamma_0\), retaining that label. Then}
{}
\begin{equation}\label{eq:actual-descent-extension}
 1\longrightarrow\Aut_A(X)\longrightarrow
 \widetilde{\Aut}_{\Gamma_0}(X)\longrightarrow\Gamma_0
 \longrightarrow1
\end{equation}
\bi{is exact.}
{}
\begin{proposition}[\bi{Actual descent criterion}{}]\label{prop:actual-descent}
\bi{A group-law-compatible integral semilinear action of \(\Gamma_0\) exists exactly when \eqref{eq:actual-descent-extension} splits. Separate lifts give surjectivity, not necessarily a splitting. Splitting of the finite labelled extension \eqref{eq:finite-extension} is insufficient.}
{}
\end{proposition}
\begin{proof}
\bi{A coherent action is precisely a homomorphic section of the centre-label map. Conversely a section supplies all automorphisms and the multiplication law. The final assertion is demonstrated below.}
{}
\end{proof}

\bi{If a specific rational semilinear action \(\alpha\) on the ambient tensor is prescribed, there is a further distinction. An integral splitting \(\beta\) gives \(c_\sigma=\beta_\sigma\alpha_\sigma^{-1}\in\Aut_A(X_\Q)\), satisfying}
{}
\begin{equation}\label{eq:descent-cocycle}
 c_{\sigma\tau}=c_\sigma\alpha_\sigma(c_\tau),\qquad
 \alpha_\sigma(c)=\alpha_\sigma c\alpha_\sigma^{-1}.
\end{equation}
\bi{It is conjugate to \(\alpha\) by a centre-linear rational automorphism \(g\in\Aut_A(X_\Q)\) exactly when \(c_\sigma=g\alpha_\sigma(g)^{-1}\), since this is equivalent to \(\beta_\sigma=g\alpha_\sigma g^{-1}\). Thus an \(\alpha\)-invariant integral representative in the marked rational orbit exists exactly when some integral splitting has trivial relative nonabelian cocycle class. Existence of a rational reference action is not automatic.}
{}

\subsection{\bi{A split coarse extension with nonsplit arithmetic descent}{}}

\begin{example}[\bi{A quadratic quaternion obstruction}{}]\label{ex:nonsplit}
\bi{There is an integral composition tensor for which every centre automorphism has an integral lift and the labelled finite extension \eqref{eq:finite-extension} splits, whereas neither the rational nor the integral arithmetic automorphism extension splits. Set}
{}
\begin{equation}\label{eq:sqrt5-algebra}
 \begin{gathered}
 F_0=\Q(s),\quad s^2=5,\qquad A_0=(2,s)_{F_0},\\
 i^2=2,\quad j^2=s,\quad ji=-ij,\qquad
 R=\Z[s]\{1,i,j,ij\},\quad T_R:R\times R\longrightarrow R.
 \end{gathered}
\end{equation}
\bi{The displayed relations make \(R\) a full unital order. The coefficient automorphism and its inverse are given by}
{}
\begin{equation}\label{eq:sqrt5-lift}
 \begin{aligned}
 \sigma(s)&=-s,&\quad\sigma(i)&=i,&\quad\sigma(j)&=(1+i)j,\\
 \sigma^{-1}(s)&=-s,&\quad\sigma^{-1}(i)&=i,&\quad
 \sigma^{-1}(j)&=(i-1)j,\\
 \sigma^2&=\Ad(2+i),&&&\quad\sigma^2(j)&=(3+2i)j.
 \end{aligned}
\end{equation}
\bi{In particular the centre group is \(\Gamma=C_2\), and each of its elements has an integral lift.}
{}
\end{example}

\begin{proof}
\bi{First, \(j(1+i)=(1-i)j\) and \((1+i)(1-i)=-1\), so \(((1+i)j)^2=-s=\sigma(s)\). The new image of \(j\) still anticommutes with \(i\). Thus \(\sigma\) respects all defining relations. Since \((i-1)(i+1)=1\), the displayed inverse is correct; both maps preserve \(R\). Squaring gives \(\sigma^2(j)=(1+i)^2j=(3+2i)j\). For \(c=2+i\), one has \(\nrd(c)=2\), \(c^{-1}=(2-i)/2\), and \(cjc^{-1}=(3+2i)j\), while \(c\) commutes with \(s\) and \(i\). This proves all identities in \eqref{eq:sqrt5-lift}.}
{}

\bi{We next exclude every semilinear involution, not merely the displayed lift. At the unique place \(w\mid5\), the extension \(F_{0,w}=\Q_5(\sqrt5)\) is ramified of degree two, with uniformizer \(s\) and residue field \(\F_5\). Since \(2\) is a nonsquare in \(\F_5\), adjoining \(\sqrt2\) gives an unramified quadratic extension of \(F_{0,w}\). Norms from this extension have even valuation, whereas \(s\) has valuation one. The quaternion norm criterion therefore makes \((2,s)_{F_{0,w}}\) a division algebra, with local invariant \(1/2\) \cite{Milne,Voight}.}
{}

\bi{Suppose that an order-two semilinear algebra automorphism \(\tau\) of \(A_0\) induces the nontrivial automorphism of \(F_0/\Q\), and put \(A_{00}=A_0^\tau\). For every \(x\in A_0\),}
{}
\begin{equation}\label{eq:sqrt5-fixed-decomposition}
 x=\frac{x+\tau(x)}2+
       s\frac{x-\tau(x)}{2s},
 \qquad A_0=A_{00}\oplus sA_{00}
       \simeq F_0\otimes_\Q A_{00}.
\end{equation}
\bi{Both coefficients are fixed by \(\tau\). The sum is direct because \(\tau(s)=-s\) and the characteristic is zero. Thus \(A_{00}\) has dimension four over \(\Q\), and the natural scalar-extension map in \eqref{eq:sqrt5-fixed-decomposition} is an algebra isomorphism. It is central simple: a nonzero two-sided ideal extends to a nonzero ideal of the simple algebra \(A_0\), hence to all of \(A_0\), and dimensions then give the whole fixed algebra; an element of its centre commutes also with \(sA_{00}\), so belongs to \(F_0^\tau=\Q\). Consequently \(A_{00}\) has degree two.}
{}

\bi{The invariant of \(A_{00}\otimes_\Q\Q_5\) is therefore either \(0\) or \(1/2\). Restriction to \(F_{0,w}\) multiplies the invariant by \([F_{0,w}:\Q_5]=2\), so its scalar extension has invariant zero \cite{Milne,Voight}. This contradicts the division invariant \(1/2\) of \(A_0\otimes_{F_0}F_{0,w}\). Hence no such \(\tau\) exists. This argument excludes descent with degree two; it does not exclude descent of the Brauer class using a larger-degree algebra over \(\Q\).}
{}

\bi{For \(T_R\), testing a multiplier on \(1\) identifies each integral adjoint order with \(R\). A coherent order-two tensor action would conjugate the first rational adjoint \(A_0\) by an order-two semilinear algebra automorphism with nontrivial centre action, which has just been excluded. Thus the rational and integral actual extensions are nonsplit, although \((\sigma,\sigma,\sigma)\) supplies an integral lift of the nontrivial centre element.}
{}

\bi{Finally, the finite labelled extension does split. The parameter \(2\) is positive at both real places of \(F_0\), so \(A_0\) is split at both places. Lemma~\ref{lem:stable-norm} therefore makes each \(\nu_i:X_i\to B_i\) bijective already in rank one, including for the nonmaximal order \(R\). Since \(\sigma(R)=R\), take \(a_\sigma=1\) in \eqref{eq:atlas-comparison}. Equation \eqref{eq:sqrt5-lift} then gives}
{}
\begin{equation}\label{eq:sqrt5-coarse-square}
 F_\sigma^2([h])=[chc^{-1}]=[hc^{-1}],
 \qquad c=2+i,\qquad \nrd(c^{-1})=\tfrac12.
\end{equation}
\bi{The rational left factor \(c\) disappears in \(X_i\); right multiplication by \(c^{-1}\) is well defined because \(\Ad(c)=\sigma^2\) preserves \(R\). Its norm factor \(1/2\) is a rational reduced norm and hence is trivial in \(B_i\). Injectivity of \(\nu_i\) gives \(F_\sigma^2=1\) on each \(X_i\). Writing \(\bar\sigma\) for the nontrivial centre label, the element \((F_\sigma,\bar\sigma)\in\widehat\Omega_w\) has order two and defines a section of \eqref{eq:finite-extension}. This proves the claimed separation between coarse and actual descent.}
{}
\end{proof}

\bi{Propositions~\ref{prop:atlas}, \ref{prop:affine}, and \ref{prop:actual-descent}, together with Example~\ref{ex:nonsplit}, prove Theorem~\ref{thm:descent-main}.}
{}

\section{\bi{Arithmetic realizations and scope}{}}\label{sec:examples}

\bi{We now realize the finite configurations by explicit integer lattices. Each example retains the three labelled edges and their actual multiplication. The proofs distinguish the finite orbit calculations from the arithmetic facts that make those calculations complete.}{}

\subsection{\bi{Unbounded genera in one rational format}{}}

\bi{Let $f$ be a product of $s$ distinct primes congruent to $1$ modulo $4$, and put}{}
\begin{equation}\label{p9-rf-order}
 R_f=\mathbb Z I_2+f\operatorname{Mat}_2(\mathbb Z),
 \qquad T_f:R_f\times R_f\longrightarrow R_f.
\end{equation}
\bi{We regard this as a composition tensor with coefficient algebra $\mathbb Q$ and vertex ranks $(2,2,2)$. Its rational tensor format is $(4,4,4)$ for every $f$.}{}

\begin{proposition}\label{p9-rf-unbounded}
\bi{The marked and unmarked genera of $T_f$ coincide and have $4^s$ classes. Every even uniform amplification identifies all source classes, whereas every odd uniform amplification separates them.}{}
\end{proposition}
\begin{proof}
\bi{Testing multiplication at $1$ shows that all three intrinsic orders are $R_f$. At $p\mid f$, its units reduce to nonzero scalar matrices, so their determinants have square residue. Conversely, a $p$-adic unit with square residue has a square root and is the determinant of a scalar unit. At other primes the unit determinant image is $\mathbb Z_p^\times$. Removing finite valuations by a rational number gives}{}
\begin{equation}\label{p9-rf-config}
 B_i\simeq(\mathrm C_2)^s,\qquad
 N=\operatorname{diag}((\mathrm C_2)^s),\qquad
 \operatorname{Gen}(T_f)\simeq((\mathrm C_2)^s)^3/N.
\end{equation}
\bi{The global sign imposes no further relation, because $-1$ is a square at all the selected primes. To verify the subgroup $N$, the stabilizer of the multiplication tensor of a unital order $R$ is}{}
\begin{equation}\label{p9-order-stabilizer}
 K=(\widehat R^\times)^3\operatorname{diag}N(\widehat R).
\end{equation}
\bi{Indeed, $aRb^{-1}=bRc^{-1}=aRc^{-1}=R$ first gives $aR=bR$, then $bRb^{-1}=R$, and finally $a,b,c$ differ by order units. At a bad prime the radical of $R_{f,p}$ is $p\operatorname{Mat}_2(\mathbb Z_p)$; its normalizer is therefore $\mathbb Q_p^\times\operatorname{GL}_2(\mathbb Z_p)$. Its determinant image supplies every square class, simultaneously at the three vertices. The same normalizer description at the good primes proves \eqref{p9-rf-config}. The norm classification is stable already in these vertex ranks, so Theorem~\ref{thm:configuration} applies with bijective vertex norm maps. The quotient has $2^{2s}$ elements. For uniform multiplicity $k$, the map is multiplication by $k$ on all three factors, and the assertion follows from their exponent two. The centre $\mathbb Q$ has no nontrivial outer action.}{}
\end{proof}

\bi{There are arbitrarily many primes $1$ modulo $4$: a prime divisor of $(2p_1\cdots p_s)^2+1$ is a new such prime. Thus the class count is unbounded while the rational format remains fixed.}{}

\bi{For $f=5$ all four classes have especially simple representatives. Put}{}
\begin{equation}\label{p9-r5-representatives}
 L_t=\mathbb Z\operatorname{diag}(t,1)+5\operatorname{Mat}_2(\mathbb Z),\quad
 T_{a,b}:L_{a/b}\times L_b\longrightarrow L_a,
 \qquad a,b\in\{1,2\},
\end{equation}
\bi{where ratios are taken modulo five. The residue lines multiply, and the determinant classes $(\bar a,\bar b,0)$ are the four distinct elements of $\mathrm C_2^3/\operatorname{diag}\mathrm C_2$. An actual uniform-two isomorphism from $T_{1,1}$ to $T_{a,b}$ uses the following vertex matrix when the corresponding parameter is $2$, and the identity otherwise:}{}
\begin{equation}\label{p9-r5-W}
 W=\begin{pmatrix}1&0&0&0\\0&3&5&0\\0&10&17&0\\0&0&0&1\end{pmatrix},
 \qquad \det W=1,\qquad
 \bar W=\operatorname{diag}(3,1)\otimes\operatorname{diag}(2,1).
\end{equation}
\bi{The first tensor factor acts invertibly on the matrix-index factor; the second changes the prescribed residue line. Away from five, all these matrices are integral units. Hence the vertex action preserves precisely the required integral lattices and their composition. For direct coordinates, a basis of $L_t$ is $\operatorname{diag}(t,1),5e_{11},5e_{12},5e_{21}$.}{}

\begin{example}\label{p9-gcd-counterexample}
\bi{For the same four-class genus the three observations $(1,2,2)$, $(2,1,2)$, and $(2,2,1)$ are all constant. Indeed, in each case $P_{\mathbf m}B=P_{\mathbf m}N$. The greatest common divisor at each vertex is nevertheless one. Thus coordinatewise gcd conditions do not replace the common subgroup $N$. By contrast, two coprime uniform multiplicities recover the norm quotient; here that quotient is the whole source genus.}{}
\end{example}

\subsection{\bi{The arithmetic reduction for two Hurwitz suborders}{}}

\bi{Let $D_H=(-1,-1)_{\mathbb Q}$, with $i^2=j^2=-1$ and $ij=-ji$, and put}{}
\begin{equation}\label{p9-hurwitz-order}
 \begin{gathered}
 h=(1+i+j+ij)/2,\qquad
 \mathcal O=\mathbb Z\langle1,i,j,h\rangle,\\
 E_p=\mathbb Z+p\mathcal O,\qquad
 T_p:E_p\times E_p\longrightarrow E_p\quad(p=5,7).
 \end{gathered}
\end{equation}
\bi{The reduced-trace discriminant of $\mathcal O$ is $-4$, so $\mathcal O$ is the maximal Hurwitz order. It is norm-Euclidean: rounding four ordinary quaternion coordinates gives squared error at most one; equality puts the point in the other Hurwitz coset, where the error is zero. The minimal-norm division argument makes every right fractional $\mathcal O$-ideal principal. Thus its usual one-sided ideal class number is one.}{}

\bi{The following reduction identifies $\mathcal O/p\mathcal O$ with $\operatorname{Mat}_2(\mathbb F_p)$:}{}
\begin{equation}\label{p9-hurwitz-reduction}
 i\longmapsto\begin{pmatrix}0&1\\-1&0\end{pmatrix},\qquad
 j\longmapsto
 \begin{cases}\begin{pmatrix}0&2\\2&0\end{pmatrix},&p=5,\\
 \begin{pmatrix}2&3\\3&5\end{pmatrix},&p=7.
 \end{cases}
\end{equation}
\bi{The images of $1,i,j,h$ are independent, and the displayed relations verify multiplicativity. The twenty-four Hurwitz units are the eight signed coordinate units and the sixteen half-integral sign vectors. Their projective image $H$ is isomorphic to $A_4$. Writing $G_p=\operatorname{PGL}_2(\mathbb F_p)$, principality of maximal-order ideals gives}{}
\begin{equation}\label{p9-hurwitz-cover}
 X_p=D_H^\times\backslash\widehat D_H^\times/\widehat E_p^\times
 \simeq H\backslash G_p,
 \qquad B_p\simeq\mathrm C_2,
 \qquad \nu_p(Hg)=[\det g].
\end{equation}
\bi{At $p$ the local unit norm group consists exactly of units with square residue, by scalar square roots. At every other prime it is the maximal-order unit norm group. Global norms are the positive rationals, and their valuations remove all finite-idele valuation data. This proves the norm assertion.}{}

\bi{The full normalizer matters. At $p$ the radical is $p\mathcal O_p$, so the normalizer is $\mathbb Q_p^\times\operatorname{GL}_2(\mathbb Z_p)$. At other odd primes the same scalar-times-unit description applies. At two, the division-algebra normalizer has one additional generator modulo scalars and units, represented by $\pi=1+i$. Put $q=\bar\pi\in G_p$. Dividing by the global element $\pi$ shows that this adelic generator acts by left multiplication by $q^{-1}$. It commutes with right multiplication by $G_p$. Since $q^2=\bar i$ projectively and $q\notin H$, it gives a fixed-point-free involution.}{}
\begin{equation}\label{p9-hurwitz-action}
 \Omega_p\simeq G_p\times\mathrm C_2,
 \qquad Hg\cdot(e,v)=Hq^{-e}gv,
 \qquad \delta(e,v)=[\det v]+e[2].
\end{equation}
\bi{The right action is faithful: the core of $H$ in $G_p$ is trivial, since $H$ is a proper subgroup of the simple group $\operatorname{PSL}_2(\mathbb F_p)$. The left involution is independent of it, since otherwise it would be a nontrivial central element of the faithful $G_p$-action. Formula~\eqref{p9-order-stabilizer} shows that this is the actual common action on all three vertex covers. Consequently}{}
\begin{equation}\label{p9-hurwitz-genus}
 \operatorname{Gen}(T_p)=X_p^3/\Omega_p.
\end{equation}
\bi{The centre is $\mathbb Q$, so marked and unmarked labelled classes coincide.}{}

\subsection{\bi{Unequal fibres and the necessity of three observations}{}}

\bi{For $p=5$, the identification $G_5\simeq S_5$ identifies $H$ with the alternating subgroup of a point stabilizer. Hence}{}
\begin{equation}\label{p9-five-model}
 X_5\simeq\{1,2,3,4,5\}\times\mathrm C_2.
\end{equation}
\bi{The norm is the second coordinate. The common group acts by an arbitrary common point permutation and an independent common sign reversal. An ordered triple of points has five equality partitions, and a triple of signs has four classes under simultaneous reversal. Thus the genus has twenty classes, five in each of its four norm fibres.}{}

\begin{table}[htbp]\centering
\caption{\bi{Amplifications of the conductor-five Hurwitz tensor. The last column gives fibre size and multiplicity.}{}}\label{p9-five-fibres}
\begin{tabular}{c r r l}\toprule
 $\mathbf m$&\bi{Target genus}{}&\bi{Source image}{}&\bi{Nonempty fibres}{}\\\midrule
 $(2,2,2)$&8&1&$20\ (1)$\\
 $(3,3,3)$&4&4&$5\ (4)$\\
 $(1,1,2)$&8&4&$4\ (2),\ 6\ (2)$\\
 $(1,1,3)$&8&8&$2\ (4),\ 3\ (4)$\\\bottomrule
\end{tabular}
\end{table}

\bi{For $(1,1,3)$, equal retained points permit two equality partitions of the original triple, whereas distinct retained points permit three. Its norm signs remain known, giving four fibres of each size. At $(1,1,2)$ the third sign is erased, doubling the sizes. Its additional four target classes have nonzero third stable coordinate and lie outside the source image. Uniform even and odd multiplicities follow directly from the norm map. This proves every entry of Table~\ref{p9-five-fibres}. In particular no group law can turn $(1,1,3)$ into a homomorphism: all nonempty fibres of a homomorphism have the same cardinality.}{}

\bi{All three normalized faces retain all pairwise equalities and all norm signs, so jointly recover every class. Any two faces fail: after relabelling the vertices, the triples $(a,b,b)$ and $(a,b,c)$, with $a,b,c$ distinct and the same norm signs, have identical retained pairs involving $a$. Every proper observation factors through one normalized face by Theorem~\ref{thm:three-main}. Therefore}{}
\begin{equation}\label{p9-five-minimum}
 s_{\mathrm{prop}}(T_5)=3.
\end{equation}

\subsection{\bi{Five classes invisible to every proper amplification}{}}

\bi{For $p=7$, the cover has twenty-eight elements and $|\Omega_7|=672$. Since $2$ is a square modulo seven, the zero-translation group is}{}
\begin{equation}\label{p9-seven-zero-group}
 \Omega_{7,0}\simeq\operatorname{PSL}_2(\mathbb F_7)\times\mathrm C_2,
 \qquad |\Omega_{7,0}|=336.
\end{equation}
\bi{Each exact norm fibre $X^\epsilon$ has fourteen elements. On either fibre write $x^*=q^{-1}x$ for the central involution. Choose}{}
\begin{equation}\label{p9-seven-five-vertices}
 \begin{gathered}
 a=H\begin{pmatrix}0&1\\3&0\end{pmatrix},\qquad
 b=H\begin{pmatrix}0&1\\3&1\end{pmatrix},\\
 c_r=H\begin{pmatrix}0&1\\3&r+2\end{pmatrix}\quad(0\le r\le3),\qquad
 c_4=H\begin{pmatrix}1&0\\1&4\end{pmatrix}.
 \end{gathered}
\end{equation}
\bi{The fourteen cosets $a,a^*,b,b^*,c_r,c_r^*$ are distinct and exhaust $X^0$. Multiplication of these explicit residue matrices gives three ordered-pair orbits on $(X^0)^2$: equality, antipodality, and different antipodal pairs, of respective sizes $14,14,168$. The stabilizer of $(a,b)$ has two elements. Its nonidentity element is left $q^{-1}$ followed by right multiplication by}{}
\begin{equation}\label{p9-seven-s}
 s=\begin{pmatrix}1&6\\5&6\end{pmatrix}.
\end{equation}
\bi{It fixes $a,a^*,b,b^*$, and its other five orbits are specified by}{}
\begin{equation}\label{p9-seven-stabilizer-orbits}
 \begin{array}{c|ccccc}
 x&c_0&c_1&c_2&c_3&c_4\\\hline
 x\cdot(1,s)&c_3^*&c_1^*&c_4^*&c_0^*&c_2^*
 \end{array}.
\end{equation}
\bi{Consequently $(a,b,c_0),\ldots,(a,b,c_4)$ represent five distinct tensor classes. All three pairs in every triple belong to the different-antipodal-pair orbit; hence all five classes have the same three-face observations. Theorem~\ref{thm:three-main} already proves equality under every proper rectangular observation. We next give both their actual integer lattices and a direct positive construction for arbitrary multipliers.}{}

\bi{For invertible residue matrices $g_1,g_2,g_3$, define}{}
\begin{equation}\label{p9-seven-lattice-definition}
 L_{ij}(g)=\{x\in\mathcal O:\bar x\in\mathbb F_7 g_i g_j^{-1}\}.
\end{equation}
\bi{These lattices have index $7^3$, their residue lines multiply compatibly, and they are locally vertex translates of $E_7$ at seven and maximal elsewhere. Thus they define actual tensors in the required genus. In the ordered basis $(1,i,j,h)$ put}{}
\begin{equation}\label{p9-seven-B}
 B(u,v,w)=\begin{pmatrix}1&0&0&0\\u&7&0&0\\v&0&7&0\\w&0&0&7\end{pmatrix},
 \qquad L(u,v,w)=B(u,v,w)\mathbb Z^4.
\end{equation}
\bi{All five representatives have $L_{12}=L(6,3,6)$. Their other edges are given in Table~\ref{p9-seven-lattice-table}; multiplication is ordinary quaternion multiplication. This specifies every tensor coefficient without an isomorphism-existence convention.}{}
\begin{table}[htbp]\centering
\caption{\bi{Five actual integral tensor representatives. Each triple denotes $L(u,v,w)$.}{}}\label{p9-seven-lattice-table}
\begin{tabular}{c c c}\toprule
 $r$&$L_{23}$&$L_{13}$\\\midrule
 $0$&$(6,3,6)$&$(1,4,1)$\\
 $1$&$(1,4,1)$&$(2,1,2)$\\
 $2$&$(2,1,2)$&$(4,2,4)$\\
 $3$&$(4,2,4)$&$(3,5,3)$\\
 $4$&$(6,3,5)$&$(6,5,6)$\\\bottomrule
\end{tabular}
\end{table}

\bi{Here is an explicit construction of isomorphisms from the representative $r=0$ to each of $r=1,2,3,4$ whenever any chosen vertex has multiplicity $k\ge2$. Write $g=(a,b,c_0)$ and $g'=(a,b,c_r)$, using the matrix representatives in \eqref{p9-seven-five-vertices}. For each omitted vertex choose the right multiplier in Table~\ref{p9-seven-witness-table}. The accompanying two Hurwitz units, ordered by the retained vertex labels, satisfy $\bar u_jg_jw\in\mathbb F_7^\times g'_j$.}{}
\begin{table}[htbp]\centering\small
\caption{\bi{Residue witnesses for the five-class family. A four-tuple $(a,b,c,d)$ denotes the matrix with rows $(a,b),(c,d)$.}{}}\label{p9-seven-witness-table}
\begin{tabular}{c c c c}\toprule
 $r$&\bi{Amplified vertex}{}&$w$&\bi{Retained units}{}\\\midrule
 $1$&1&$(1,3,0,2)$&$(h-1-i,h-1-i)$\\
 $1$&2&$(1,0,2,2)$&$(h-1,-i)$\\
 $2$&1&$(1,4,1,6)$&$(-j,h-i-j)$\\
 $2$&2&$(1,1,0,2)$&$(h-1-i,h-1-i)$\\
 $3$&1&$(1,2,0,4)$&$(h-i,h-i)$\\
 $3$&2&$(1,3,2,0)$&$(h-i-j,h-1-i-j)$\\
 $4$&1&$(1,3,6,1)$&$(h-1,-h)$\\
 $4$&2&$(0,1,5,0)$&$(-i,h-1-i)$\\
 $1,2,3,4$&3&$(1,0,0,1)$&$(1,1)$\\\bottomrule
\end{tabular}
\end{table}

\bi{At the amplified vertex $s$, set $A=g'_s w^{-1}g_s^{-1}$. Its determinant is a square; choose $\lambda\in\mathbb F_7^\times$ with $\det(\lambda A)=1$. The repeated block $\operatorname{diag}(\lambda A,\ldots,\lambda A)$ is in $\operatorname{SL}_{2k}(\mathbb F_7)$. Factor it into elementary matrices. An elementary entry joining distinct quaternion blocks lifts through $\mathcal O\twoheadrightarrow\operatorname{Mat}_2(\mathbb F_7)$ to an elementary matrix over $\mathcal O$. For two indices in one block choose an index in another block and use}{}
\begin{equation}\label{p9-seven-elementary-lift}
 E_{uv}(t)=[E_{uz}(t),E_{zv}(1)].
\end{equation}
\bi{The resulting matrix and the reversed inverse word belong to $\operatorname{GL}_k(\mathcal O)$. Together with the two retained units, their vertex action sends all source residue lines exactly onto the target lines. At all other primes it preserves the maximal lattices. It therefore gives an actual integral tensor isomorphism. This construction works for every integer $k\ge2$, not just for the normalized multiplier three. Amplifying the other vertices then gives every nonidentity rectangular format. Pairwise nonisomorphism before amplification follows from the complete stabilizer computation \eqref{p9-seven-stabilizer-orbits} and the arithmetic genus parametrization, so these are permanently invisible classes.}{}

\bi{For completeness, the entire fibre decomposition is small enough to describe. In a norm-zero triple there are ten pair-data profiles occupying at most two antipodal pairs: one all-equal profile, three profiles using one antipodal pair with two equal entries, and six profiles using exactly two antipodal pairs. Each is a single tensor class. The profile using three different antipodal pairs has the five classes above. Thus that norm fibre has fifteen classes.}{}

\bi{The mixed-norm calculation uses the three orbits on $X^0\times X^1$, of sizes $56,56,84$. Representatives are $(a,d_0),\allowbreak(a,d_2),\allowbreak(a,d_3)$, respectively, where $d_t=H\left(\begin{smallmatrix}0&1\\1&t\end{smallmatrix}\right)$. For the fixed pair $(a,b)$, the intersections of their relation fibres have sizes}{}
\begin{equation}\label{p9-seven-cross-table}
 \begin{pmatrix}1&1&2\\1&1&2\\2&2&2\end{pmatrix}.
\end{equation}
\bi{Each entry is one orbit of the two-element pair stabilizer. Equal same-norm vertices give three classes, antipodal vertices give three, and different antipodal pairs give nine. These fifteen mixed-norm classes are all distinguished by pair data. Coordinate permutations and common norm translation yield the other two mixed profiles. Hence}{}
\begin{equation}\label{p9-seven-total}
 |\operatorname{Gen}(T_7)|=60,\qquad
 \text{\bi{all-proper fibre sizes}{}} =
 1\ (55\text{\bi{ times}{}}),\quad5\ (1\text{\bi{ time}{}}),
 \qquad s_{\mathrm{prop}}(T_7)=\infty.
\end{equation}
\bi{As an independent count, the numbers of group elements with fixed-point counts $(0,0),(2,2),(4,4),(14,14)$ on $(X^0,X^1)$ are $195,119,21,1$. Burnside's formula gives fifteen orbits for every prescribed triple of norm signs. This confirms the total sixty; the pair stabilizers, rather than this total alone, prove the stated fibre decomposition.}{}

\subsection{\bi{Discriminant eleven and the complete observation spectrum}{}}

\bi{Let $D=(-1,-11)_{\mathbb Q}$, and set}{}
\begin{equation}\label{p9-eleven-order}
 i^2=-1,\quad j^2=-11,\quad ij=-ji,\quad
 u=(1+j)/2,\quad v=iu,\quad O=\mathbb Z\{1,i,u,v\}.
\end{equation}
\bi{The integral multiplication table is determined by}{}
\begin{equation}\label{p9-eleven-table}
 \begin{gathered}
 u^2=u-3,\quad iu=v,\quad ui=i-v,\quad iv=-u,\quad vi=u-1,\\
 uv=3i,\quad vu=v-3i,\quad v^2=-3.
 \end{gathered}
\end{equation}
\bi{For $x=a+bi+cu+dv$ the norm is}{}
\begin{equation}\label{p9-eleven-norm}
 \operatorname{nrd}(x)=a^2+ac+3c^2+b^2+bd+3d^2
 =(a+c/2)^2+(b+d/2)^2+\frac{11}{4}(c^2+d^2).
\end{equation}
\bi{The trace Gram determinant is $-121$. The algebra is ramified exactly at eleven and infinity: at eleven the symbol is $(-1/11)=-1$, at two the odd-unit formula gives $+1$, and at all remaining finite primes it is split. Hence the order discriminant equals the algebra discriminant and $O$ is maximal; these are the usual quaternion order criteria \cite{Voight}.}{}

\bi{An explicit reduction to $\operatorname{Mat}_2(\mathbb F_2)$ is}{}
\begin{equation}\label{p9-eleven-mod-two}
 i\longmapsto\begin{pmatrix}1&1\\0&1\end{pmatrix},\quad
 u\longmapsto\begin{pmatrix}0&1\\1&1\end{pmatrix},\quad
 v\longmapsto\begin{pmatrix}1&0\\1&1\end{pmatrix}.
\end{equation}
\bi{The relations and independence of the four basis images prove that this is an algebra isomorphism. The inverse image of the right ideal with zero first row is}{}
\begin{equation}\label{p9-eleven-ideal}
 \begin{split}
 I&=\{a+bi+cu+dv:a+b+d\equiv b+c\equiv0\pmod2\}\\
  &=\mathbb Z\langle2,-1+i+u,2u,-1+v\rangle.
 \end{split}
\end{equation}
\bi{This is an index-four locally principal right $O$-ideal: at two it is $\operatorname{diag}(2,1)\operatorname{Mat}_2(\mathbb Z_2)$ after a splitting, and it equals $O$ elsewhere. It is not principal. If $I=\alpha O$, then $\alpha\in I$ and $\operatorname{nrd}(\alpha)=2$. Formula~\eqref{p9-eleven-norm} forces $c=d=0$ and $a,b\in\{1,-1\}$; all four possibilities violate $b+c\equiv0\pmod2$.}{}

\bi{The multiplication tensors $T_O:O\times O\to O$ and $T_I:I\times O\to I$ are locally isomorphic. They are globally nonisomorphic even without a centre marking. Indeed, a rational vertex isotopy, with $g$ its third vertex, would give $O'=gOg^{-1}$ and elements $a,b$ satisfying}{}
\begin{equation}\label{p9-eleven-nonisomorphism}
 aO'b^{-1}=I,\qquad bO'=O,\qquad aO'=I.
\end{equation}
\bi{The first and third equations give $Ib^{-1}=I$. The right order of $I$ is $O$, so $b\in O^\times$. The second equation then gives $O'=O$, and the third makes $I$ principal, a contradiction.}{}

\bi{There is nevertheless an explicit stabilization. Put}{}
\begin{equation}\label{p9-eleven-stabilization}
 \begin{gathered}
 q=-1-i+u\in I,\qquad q^2+q+4=0,\qquad \operatorname{nrd}(q)=4,\\
 U=\begin{pmatrix}2&q\\q&-2\end{pmatrix},\qquad
 U^{-1}=\begin{pmatrix}(1+q)/2&-1\\-1&-(1+q)/2\end{pmatrix}.
 \end{gathered}
\end{equation}
\bi{All entries of $U$ lie in $I$, and $U^2=-qI_2$. Left multiplication by $q$ has rational determinant $\operatorname{nrd}(q)^2=16$, so $|\det_{\mathbb Q}U|=16$. Since $[O^2:I^2]=16$, the inclusion $UO^2\subseteq I^2$ is equality. Thus $U:O^2\to I^2$ is an integral right-module isomorphism, with the displayed inverse. Acting by $U$ on the first and output edges and by the identity on the middle edge gives}{}
\begin{equation}\label{p9-eleven-tensor-isomorphism}
 \operatorname{Amp}_{(2,1,1)}T_O\simeq
 \operatorname{Amp}_{(2,1,1)}T_I,
 \qquad U(xy)=(Ux)y.
\end{equation}

\bi{The maximal-order class-number formula, in the notation of Yu's preprint equation~(3.6) \cite{Yu}, gives}{}
\begin{equation}\label{p9-eleven-class-number}
 |X_i|=\frac{11-1}{12}
 +\frac13\left(1-\left(\frac{-3}{11}\right)\right)
 +\frac14\left(1-\left(\frac{-4}{11}\right)\right)=2.
\end{equation}
\bi{Thus $X_i=\{[O],[I]\}$. All stable norm groups are trivial, since maximal local orders have full unit norm groups and every finite-idele valuation is removed by a positive rational number. The effective common action is trivial as well. At split primes the maximal-order normalizer is scalar times units; at eleven its remaining quotient is generated by the rational element $j=2u-1$, which normalizes $O$ and has norm eleven. Right multiplication by $j$ fixes $[O]$ and hence the other point of the two-element class set. Central ideles act trivially because the ordinary ideal class group of $\mathbb Q$ is trivial. Formula~\eqref{p9-order-stabilizer} accounts for every stabilizer element.}{}

\bi{The genus is therefore the Boolean cube $\{[O],[I]\}^3$. An amplification forgets exactly those coordinates whose multiplicity is at least two, so its target has $2^{\#\{i:m_i=1\}}$ classes. One face loses a coordinate and cannot separate the eight source classes; two distinct faces recover all three coordinates. If the reference is first amplified at vertex one, its four-class genus is unchanged by a further proper amplification at that already stable vertex.}{}

\begin{table}[htbp]\centering
\caption{\bi{Arithmetic realization of every possible freely chosen observation number.}{}}\label{p9-observation-spectrum}
\begin{tabular}{l r c}\toprule
 \bi{Reference tensor}{}&\bi{Genus size}{}&$s_{\mathrm{prop}}$\\\midrule
 $\mathcal O\times\mathcal O\to\mathcal O$ \bi{(Hurwitz)}{}&1&0\\
 $\operatorname{Amp}_{(2,1,1)}T_O$ \bi{(discriminant eleven)}{}&4&1\\
 $T_O$ \bi{(discriminant eleven)}{}&8&2\\
 $T_5$&20&3\\
 $T_7$&60&$\infty$\\\bottomrule
\end{tabular}
\end{table}
\bi{The first row follows from Hurwitz class number one; the preceding arguments prove both existence and minimality in all other rows. Table~\ref{p9-observation-spectrum} concerns freely chosen nonidentity rectangular observations, not the minimum support inside an externally prescribed family.}{}

\subsection{\bi{Linked units in a fixed quadratic field}{}}

\bi{The common stabilizer can retain arbitrarily much information even when the three individual lattice classes have been fixed. Let}{}
\begin{equation}\label{p9-pell-setup}
 S=\mathbb Z[t],\quad t^2=2,\quad\varepsilon=1+t,\quad
 O_d=\mathbb Z+dS,\quad
 \varepsilon^N=g+ft\quad(N\ge2).
\end{equation}
\bi{The $N$ marked tensors}{}
\begin{equation}\label{p9-pell-tensors}
 X_j:O_f\times O_g\longrightarrow\varepsilon^j f^{-1}O_f,
 \qquad(x,y)\longmapsto xy,\qquad 0\le j<N,
\end{equation}
\bi{have the same individual lattice classes and are all in one marked local type. To see product inclusion, $f^{-1}O_f$ contains $S$, and multiplication by the unit $\varepsilon^j$ preserves $S$. At primes dividing $f$, the order $O_g$ is maximal and the scalar pair $(1,\varepsilon^j)$ gives the local comparison; away from $f$, the output is maximal and the identity comparison suffices. Here $\gcd(f,g)=1$ follows from the Pell identity.}{}

\bi{For clarity, the unit calculation is elementary. Rounding the coefficients of $x+yt$ gives an absolute norm error less than one, so $S$ is norm-Euclidean. Reducing a positive real embedding to $[1,1+\sqrt2)$ shows that its only reduced unit is $1$; therefore $S^\times=\{\pm\varepsilon^r:r\in\mathbb Z\}$. Write $\varepsilon^r=a_r+b_rt$ for $r\ge1$. The sequence $b_r$ is strictly increasing. The exponents with $f\mid b_r$ form a subgroup, and their least positive member is $N$. The exponents with $g\mid b_r$ also form a subgroup; their least positive member divides $2N$, since $b_{2N}=2gf$, and exceeds $N$, since $b_r\le f<g$ for $r\le N$. It is therefore $2N$. Hence}{}
\begin{equation}\label{p9-pell-units}
 O_f^\times=\{\pm\varepsilon^{Nn}:n\in\mathbb Z\},\qquad
 O_g^\times=\{\pm\varepsilon^{2Nn}:n\in\mathbb Z\},\qquad
 S^\times/(O_f^\times O_g^\times)\simeq\mathrm C_N.
\end{equation}
\bi{A marked isomorphism $X_j\to X_k$ must use scalars $\alpha\in O_f^\times$ and $\beta\in O_g^\times$, and the output condition is $\alpha\beta\varepsilon^{j-k}\in O_f^\times$. This is equivalent to $j=k$ modulo $N$. The full joint fibre over the fixed three individual lattice classes is the quotient in \eqref{p9-pell-units}: local units from $O_f$ and $O_g$ generate all completed $S$-units because one order is maximal at each prime. Conjugation sends $\varepsilon$ to $-\varepsilon^{-1}$ and therefore acts by $j\mapsto-j$. This fibre alone has $\lfloor N/2\rfloor+1$ unmarked classes. Its marked ambiguity is unbounded in the single fixed field $\mathbb Q(\sqrt2)$.}{}

\subsection{\bi{A quartic arithmetic action with 220 classes}{}}

\bi{Let $A=\mathbb Q(\zeta_8)$ and $S=\mathbb Z[\zeta_8]$. At seventeen use the four evaluations of $(t,i)=(\sqrt2,\sqrt{-1})$ at $(6,4),(6,-4),(-6,4),(-6,-4)$. Put}{}
\begin{equation}\label{p9-quartic-planes}
 \begin{gathered}
 M_\lambda=\{(x,y,x+y,x+\lambda y):x,y\in\mathbb F_{17}\},\\
 I_{\lambda,w}=\{z\in S:z\bmod17S\in wM_\lambda\},\qquad
 T:I_{3,1}\times S\longrightarrow S.
 \end{gathered}
\end{equation}
\bi{These are actual integral multiplication tensors. The multiplier ring of $I_{\lambda,1}$ is $\mathbb Z+17S$, since a diagonal endomorphism preserving the plane must be scalar. The lattice is noninvertible over its own multiplier ring: a normalized principal local ideal reduces to a line, whereas this plane has dimension two.}{}

\bi{We recall the arithmetic inputs to the finite action. The power-basis discriminant is $256$. The translate $(X+1)^4+1$ is Eisenstein at two; the distinct valuations of its powers modulo four prove local maximality there. The discriminant handles odd primes. Minkowski's bound is $24/\pi^2<3$, and the prime ideal of norm two is generated by $1-\zeta_8$, so $h(S)=1$. The units are generated by $\zeta_8$ and $\varepsilon=1+t$. Indeed, $u\bar u$ is a totally positive unit $\varepsilon^{2n}$ in $\mathbb Z[t]$. Write $u\varepsilon^{-n}=\sum_{r=0}^3c_r\zeta_8^r$. Averaging its four complex absolute squares gives $\sum_rc_r^2=1$, proving the assertion. Their four residues are respectively $(15,8,2,9)$ and $(7,7,12,12)$.}{}

\bi{Coordinate scalings and row operations classify the local plane by the cross ratio of its four projective columns. All local permutations give the six values}{}
\begin{equation}\label{p9-quartic-types}
 \lambda\in\{3,6,8,10,12,15\}.
\end{equation}
\bi{The global coefficient group is generated by $\pi=(12)(34)$ and $\rho=(13)(24)$ and preserves each value of $\lambda$. Thus the six local atlas components are not merged globally. To compute the marked classes in one component, write $w=(1,3^a,3^b,3^c)$. The two unit relations are $(4,8,12)$ and $(0,2,2)$ modulo sixteen. The quotient coordinates}{}
\begin{equation}\label{p9-quartic-class-group}
 (x,y,z)=(a\bmod4,b\bmod2,c-a-b\bmod16),
 \qquad C=\mathbb Z/4\oplus\mathbb Z/2\oplus\mathbb Z/16
\end{equation}
\bi{give exactly $128$ marked classes. Here the common local scalar ambiguity is divided out before the global units; the other two maximal edges contribute no extra classes because $h(S)=1$.}{}

\bi{The linear parts of the global action are}{}
\begin{equation}\label{p9-quartic-linear}
 \pi(x,y,z)=(-x,y+z,-z),\qquad
 \rho(x,y,z)=(x+z,y,-z).
\end{equation}
\bi{They are insufficient. If $L=\log_3\lambda$ and $M=\log_3(\lambda-1)$ in $\mathbb F_{17}^\times$, the actual translations are}{}
\begin{equation}\label{p9-quartic-translations}
 t_\pi=(L,L,-2L),\qquad t_\rho=(L,L-M,-2L).
\end{equation}
\bi{These translations follow from the arithmetic plane identities}{}
\begin{equation}\label{p9-quartic-plane-witnesses}
 \begin{gathered}
 \pi M_\lambda=d_\pi M_\lambda,\qquad
 \rho M_\lambda=d_\rho M_\lambda,\\
 d_\pi=(1,\lambda,\lambda,1),\qquad
 d_\rho=(1,-\lambda,\lambda/(\lambda-1),-1/(\lambda-1)).
 \end{gathered}
\end{equation}
\bi{For example, swapping the first two coordinates and the last two of $(x,y,x+y,x+\lambda y)$ gives the first identity after the change of parameters $(x',y')=(y,x/\lambda)$. The second is verified by the same two-coordinate substitution. Reducing the coordinate logarithms modulo the unit relations gives \eqref{p9-quartic-translations}, so the affine action is forced by the integral lattices.}{}

\bi{Solving the three affine fixed-point equations gives the counts in Table~\ref{p9-quartic-table}. The identity fixes all $128$ elements; Burnside's formula gives the last column.}{}
\begin{table}[htbp]\centering
\caption{\bi{The actual quartic affine orbits.}{}}\label{p9-quartic-table}
\begin{tabular}{c r r r r}\toprule
 $\lambda$&$|\operatorname{Fix}(\pi)|$&$|\operatorname{Fix}(\rho)|$&$|\operatorname{Fix}(\pi\rho)|$&\bi{Classes}{}\\\midrule
 3&0&0&32&40\\
 6&0&16&0&36\\
 8&8&0&0&34\\
 10&0&0&32&40\\
 12&0&16&0&36\\
 15&8&0&0&34\\\bottomrule
\end{tabular}
\end{table}
\bi{Equivalently, the three fixed counts are $8[2\mid L]$, $16[2\mid L-M]$, and $32[2\mid M]$. Summing the six contributions gives $220$. Omitting the translations gives $46$ orbits in each component, hence $276$, which is incorrect for this arithmetic configuration. Neither number is the usual ideal class number of $\mathbb Q(\zeta_8)$; that number is one. Complete representatives are obtained by taking the least $(x,y,z)$ in each affine orbit and using $w=(1,3^x,3^y,3^{x+y+z})$ in \eqref{p9-quartic-planes}.}{}

\subsection{\bi{Nonprojective edges and the output defect}{}}

\bi{The preceding nonmaximal-order multiplication examples have locally free edges over their vertex orders. A separate example is needed to establish the larger scope of the theory. For a prime $p$, put}{}
\begin{equation}\label{p9-nonprojective-setup}
 E=\begin{pmatrix}\mathbb Z&\mathbb Z\\p^2\mathbb Z&\mathbb Z\end{pmatrix},\qquad
 U=\mathbb Z e_1+p\mathbb Z e_2,\qquad
 M=\begin{pmatrix}\mathbb Z&\mathbb Z\\p\mathbb Z&p\mathbb Z\end{pmatrix},\qquad
 Y:E\times M\longrightarrow M.
\end{equation}
\bi{This is rationally two-by-two matrix multiplication. Its middle adjoint order is exactly $E$, because $Ea\subseteq E$ and $1\in E$ force $a\in E$, and $E$ preserves $M$. The upper-left entry modulo $p$ defines a unital homomorphism $E\to\mathbb F_p$. A unital two-by-two matrix-unit system in $E$ would therefore give a unital map $\operatorname{Mat}_2(\mathbb F_p)\to\mathbb F_p$, impossible by simplicity and dimension. Thus $Y$ has no coherent middle matrix units of size two and cannot be an integral uniform-two amplification of a scalar-format tensor. This is an obstruction to existence of descent, rather than a failure of local cancellation.}{}

\bi{The nonprojectivity is genuine. Over $\mathbb Z_p$, the radical and its action are}{}
\begin{equation}\label{p9-nonprojective-radical}
 J=\operatorname{rad}E_p=
 \begin{pmatrix}p\mathbb Z_p&\mathbb Z_p\\p^2\mathbb Z_p&p\mathbb Z_p\end{pmatrix},
 \qquad JU_p=pU_p.
\end{equation}
\bi{The map $E_p\to U_p$, $a\mapsto a(e_1+pe_2)$, is onto and induces an isomorphism of semisimple heads. If $U_p$ were projective, the map would split. Its complementary summand would have zero quotient modulo $J$, hence be zero by Nakayama. This contradicts the respective $\mathbb Z_p$-ranks four and two. Therefore $U_p$, and consequently $M_p=U_p\oplus U_p$, is not projective. No step of Theorems~\ref{thm:local-main} and~\ref{thm:configuration} requires replacing this edge by a projective lattice.}{}

\bi{Even projective edges need not form a standard vertex-Hom model. Take $A=\mathbb Q$, $L_{12}=L_{23}=\mathbb Z$, and $L_{13}=p^{-1}\mathbb Z$. All edges are free over the maximal centroid, but linearized multiplication has cokernel $\mathbb Z/p$. This defect cannot occur for the corresponding standard vertex-Hom composition, whose linearization is onto. More generally, for every integral bilinear map $\mu$ and every positive rectangular multiplicity,}{}
\begin{equation}\label{p9-output-cokernel}
 \operatorname{coker}(\operatorname{Amp}_{\mathbf m}\mu)_{\mathrm{lin}}
 \simeq
 (\operatorname{coker}\mu_{\mathrm{lin}})^{\oplus m_1m_3}.
\end{equation}
\bi{Every output entry lies in the original product image, and one fixed middle index realizes each original product independently in any specified output entry. This identifies the entire amplified image and proves \eqref{p9-output-cokernel}. In particular the finite output defect is retained by every amplification, and is recovered from any one of them by its finite-abelian-group elementary divisors. Keeping the actual lattices, instead of saturating them, is essential both for this defect and for the preceding nonprojective example.}{}

\subsection{\bi{Scalar multiplication and the joint unit obstruction}{}}\label{p9-scalar-comparison}
\bi{The scalar commutative case makes the synchronization already visible without matrix coordinates. Suppose that \(A=F\) is commutative finite étale and \(n_1=n_2=n_3=1\). For the three given lattices put}
{}
\begin{equation}\label{p9-scalar-data}
 \begin{gathered}
 R_{ij}=\{a\in A:aL_{ij}\subseteq L_{ij}\},\qquad
 k=A^\times,\quad D=(A\otimes_\Q\Af)^\times,\quad
 V_{ij}=\widehat R_{ij}^{\times},\\
 \partial(a,b,c)=ab/c,\quad D_0=\ker(\partial:D^3\to D),\quad
 k_0=D_0\cap k^3,\\
 V=V_{12}\times V_{23}\times V_{13},\quad
 V_0=D_0\cap V,\quad V_*=V_{12}V_{23}V_{13}\subseteq D.
 \end{gathered}
\end{equation}
\bi{An element of \(D\) fixes \(\widehat L_{ij}\) exactly when it belongs to \(V_{ij}\). The vertex-to-edge map \((h_1,h_2,h_3)\mapsto(h_1/h_2,h_2/h_3,h_1/h_3)\) is onto \(D_0\), with common diagonal kernel. It takes \(K_T\) onto \(V_0\) and the rational vertex group onto \(k_0\). Consequently}
{}
\begin{equation}\label{p9-scalar-genus}
 \Gen_A(T)\simeq D_0/(k_0V_0)\simeq B/N.
\end{equation}
\bi{The second identification is the determinant configuration of Corollary~\ref{cor:abelian}; its vertex orders are \(R_{12}\cap R_{13}\), \(R_{12}\cap R_{23}\), and \(R_{23}\cap R_{13}\). It does not replace the three multiplier orders by one maximal order.}
{}

\begin{proposition}[\bi{The joint unit sequence}{}]\label{p9-joint-unit-sequence}
\bi{Define the group of compatible separate lattice classes by}
{}
\begin{equation}\label{p9-separate-class-kernel}
 \mathcal B=\ker\left(
 \prod_{ij=12,23,13}D/(kV_{ij})
 \xrightarrow{\ [a],[b],[c]\mapsto[ab/c]\ }
 D/(kV_*)\right).
\end{equation}
\bi{There is a natural exact sequence of finite abelian groups}
{}
\begin{equation}\label{p9-unit-exact}
 1\longrightarrow
 \frac{k\cap V_*}{R_{12}^{\times}R_{23}^{\times}R_{13}^{\times}}
 \longrightarrow D_0/(k_0V_0)
 \longrightarrow\mathcal B\longrightarrow1.
\end{equation}
\bi{No splitting is asserted.}
{}
\end{proposition}
\begin{proof}
\bi{The last map records the three separate scalar classes. Its image lies in \(\mathcal B\). Conversely, a representative \(d\in D^3\) of an element of \(\mathcal B\) has \(\partial d\in kV_*\). Choose \(r\in k^3\) and \(v\in V\) with \(\partial r\,\partial v=\partial d\). Then \(dr^{-1}v^{-1}\in D_0\) represents the same three separate classes, proving surjectivity.}
{}

\bi{A class in the kernel has a representative \(d=rv\in D_0\), with \(r\in k^3\), \(v\in V\), and therefore \(q=\partial r=(\partial v)^{-1}\in k\cap V_*\). Another such factorization changes \(r\) by an element of \(k^3\cap V=\prod_{ij}R_{ij}^{\times}\); hence it changes \(q\) by a product of the three rational unit groups. Multiplication of \(d\) by \(k_0V_0\) leaves this class unchanged. Conversely, for \(q\in k\cap V_*\), choose \(r\in k^3\), \(v\in V\) with \(\partial r=q\), \(\partial v=q^{-1}\). The class of \(rv\) is independent of these choices modulo \(k_0V_0\), and changing \(q\) by the stated unit product does not change it. These constructions are inverse homomorphisms between the kernel and the first quotient, proving exactness. Finiteness follows from \eqref{p9-scalar-genus}.}
{}
\end{proof}

\bi{Thus the three individual lattice classes can miss a genuine unit compatibility obstruction. The real quadratic family above realizes arbitrarily large such kernels within one fixed field. The obstruction belongs to the synchronized multiplication problem; it is not the ordinary ideal class group of that field.}
{}

\subsection{\bi{The classical projective Hom model}{}}\label{p9-hom-comparison}
\bi{Let \(A\) be commutative finite étale, let \(S\) be its maximal order, and let \(P_i\) be finite projective \(S\)-modules of constant positive ranks \(n_i\). Rational trivializations place the composition tensor}
{}
\begin{equation}\label{p9-projective-model}
 \Hom_S(P_2,P_1)\times\Hom_S(P_3,P_2)
 \longrightarrow\Hom_S(P_3,P_1),\qquad (f,g)\longmapsto f\circ g,
\end{equation}
\bi{in our framework. Put \(C=\Cl(S)\). Here the configuration and all its maps reduce to}
{}
\begin{equation}\label{p9-projective-diagram}
 \begin{gathered}
 B_i=C,\qquad N=\{(n_1c,n_2c,n_3c):c\in C\},\\
 C^3/N\longrightarrow
 C^3/\{(m_1n_1c,m_2n_2c,m_3n_3c):c\in C\},
 \qquad[(x_i)]\longmapsto[(m_ix_i)].
 \end{gathered}
\end{equation}
\bi{The coordinates are Steinitz classes relative to the reference modules \(P_i\). A common invertible \(S\)-module \(I\) changes the absolute classes by \((n_i[I])_i\), since \(\det(P_i\otimes_S I)\simeq\det(P_i)\otimes_S I^{\otimes n_i}\). The common line-module ambiguity is classical; compare Rosenberg--Zelinsky's description of faithful projective modules with isomorphic endomorphism algebras \cite[Lemma~9]{RosenbergZelinsky}.}
{}

\begin{proof}[\bi{Verification of \eqref{p9-projective-diagram}}{}]
\bi{Locally each \(P_i\) is free and its adjoint order is \(\End_S(P_i)\). A matrix normalizing a full matrix order over a discrete valuation ring is a scalar times an integral unit: in Smith form, invariance of every matrix unit forces all elementary-divisor valuations to be equal. Therefore a common stabilizer element has local components \(z_i u_i\). Equality of each Hom lattice forces \(z_i/z_j\) to be a local unit on all three edges. Absorb these unit ratios into the \(u_i\); the remaining scalar is common. Globally this gives}
{}
\begin{equation}\label{p9-projective-stabilizer}
 \mathcal E_i=\End_S(P_i),\qquad
 U_i=\Aut_{\widehat S}(\widehat P_i),\qquad
 K_T=U\,\diag\bigl((A\otimes_\Q\Af)^\times\bigr).
\end{equation}
\bi{The determinant of \(U_i\) is \(\widehat S^\times\), so each \(B_i=C\). A common scalar idele of ideal class \(c\) has determinant class \(n_ic\) at vertex \(i\), proving the formula for \(N\). Adelic reconstruction gives all tensors of the genus as Hom composition on projective lattices \(Q_i\). Repeating the vertex module \(m_i\) times multiplies its relative determinant class by \(m_i\), and repeats the common scalar with exponent \(m_in_i\). This proves the full source and target formula.}
{}
\end{proof}

\bi{This model is an exact special case, not a replacement for arbitrary compatible lattices. Its projectivity and maximality explain the collapse to class groups. The preceding nonprojective example and the definite quaternion examples require the larger framework.}
{}

\subsection{\bi{Classical inputs and the contribution boundary}{}}\label{p9-classical-boundary}
\bi{Adelic patching and class-set finiteness are classical \cite[Section~2.1 and Theorem~5.1]{Borel}. Genus, stable-class and cancellation theory already separate an actual lattice class from its stable image \cite{Jacobinski,Frohlich,SmertnigVoight}. In particular, nontrivial unstable norm fibres are not new in themselves. The use of \(X_i\) together with \(\nu_i\) retains that distinction at each vertex and each rectangular stage.}
{}

\bi{The strongest relevant norm theorem applies to an arbitrary compact open subgroup, not merely maximal-order units \cite[Section~5, equations (5.1)--(5.4)]{Yu}. Once the norm-one factors of \(H\) satisfy strong approximation, it also gives the classification for any open subgroup \(K'\subset H(\Af)\), even when \(K'\) is noncompact:}
{}
\begin{equation}\label{p9-open-stabilizer-norm}
 H(\Q)\backslash H(\Af)/K'
 \simeq
 \frac{\nrd H(\Af)}{\nrd H(\Q)\,\nrd K'}.
\end{equation}
\bi{Indeed choose a compact open \(U'\subset K'\). If two representatives have equal right-hand classes, right multiplication of one by an element of \(K'\) makes their norms equal modulo rational norms. They then have equal \(U'\)-classes by the compact-open theorem, hence equal \(K'\)-classes. Surjectivity follows from the definition of the norm image. This proof does not require \(U'\) to be normal in \(K'\). Thus neither coupling nor noncompactness of a stabilizer alone yields a new stable genus theorem. The positivity subgroup is already present in \(\nrd H(\Q)\).}
{}

\bi{The matrix-unit and corner mechanism is Morita theory in explicit form. Wilson's scalar rings, matrix-isotopy description and full-idempotent condensation are direct antecedents \cite[Section~3, Theorems~1.4 and~6.1]{Wilson}; related corner and crossed-product reductions for orders occur in \cite[Proposition~4.15 and Corollary~4.16]{Eisele}. One hypothesis must be retained: Wilson's full nondegeneracy includes generation of the output by products. Here the integral product span can have a nonzero finite cokernel. Accordingly the integral adjoint and corner proofs above work directly with all three given lattices. Their use of projectivity is confined to an idempotent summand of a free vertex module.}
{}

\bi{Balanced ideal triples and their common scaling relation belong to higher composition laws \cite{Bhargava,ODorney}. The distinction between a balanced triple and its three separate ideal classes is already explicit in that theory. Noninvertible ideal classes, multiplicator orders, Picard actions, and single-ideal local classification are likewise established subjects \cite{Marseglia,MarsegliaLocal}. In a recent structural formulation, Grochow, Qiao, Stange and Sun identify \(\GL_2(\Z)^3\)-orbits of integral \(2\times2\times2\) tensors with unoriented quadratic balanced ideal triples for nonzero nonsquare \emph{fundamental} discriminants \cite[Theorem~4.4]{GrochowQiaoStangeSun}. This specific discriminant hypothesis remains part of that comparison. These antecedents do not by themselves give the arbitrary-order, noncommutative diagram of all prescribed rectangular amplifications.}
{}

\bi{The orbit question behind the three faces is also classical: does the orbit information on all pairs determine the orbit of a triple? It belongs to the relational-complexity framework of permutation groups \cite{CherlinMartinSaracino,GillSpiga}. The three vertex sets can be placed in a disjoint union with their colours retained. Our double-orbit calculation is elementary; it is not a new abstract permutation-group theorem, and triple determination does not assert binary determination at every tuple length. The arithmetic assertion is that every proper matrix observation is controlled by these three normalized faces of one actual lattice stabilizer configuration.}
{}

\bi{The contribution is therefore a simultaneous structural theorem. The three actual integral edge lattices produce one finite configuration with their coupled stabilizer action; that configuration determines every prescribed rectangular layer, the complete target genera and every joint fibre. Its unstable permutation data give the exact limit of proper recovery, and its affine atlas must be distinguished from the arithmetic arrows required for coherent descent. The explicit arithmetic realizations establish that none of these distinctions can be removed in general.}
{}

\bi{The public exact-catalysis papers \cite{LiuLiu0,LiuLiu1} provide the surrounding arithmetic tensor setting; their conversion and catalyst-cost questions differ from the fixed integral-isomorphism diagrams considered here. Strassen's asymptotic framework \cite{Strassen} and the original adelic tensor comparisons \cite{OpenAI11,OpenAI14} address further comparison structures. None of these models is identified with a prescribed rectangular amplification genus merely by sharing arithmetic or tensor terminology.}
{}

\subsection{\bi{Reusable interfaces and the scope of reconstruction}{}}\label{p9-interfaces}
\bi{The finite configuration determines a coarse amplification diagram within a fixed labelled rational type and fixed marked local type. Reconstructing representatives also uses the reference lattices and adelic elements. An abstract finite configuration alone does not reconstruct the coefficient algebra, distinguish rational formats, or recover the arithmetic automorphism groups. The local-marking atlas supplies the allowed centre changes and the global affine identifications needed to pass to unmarked classes.}
{}

\bi{For subsequent network gluing, the reusable data are the actual tensor groupoids and their composition of arrows, together with the common local atlas and the distinction between separate lifts and coherent actions. For subsequent stable classification, they are the original integral classes, the natural amplification maps, the full coarse diagram and its permanently invisible fibres. Compatible matrix units make corner restriction an explicit operation on decorated objects and arrows. These interfaces do not assert recovery of general network topology, classification of permanent arithmetic cycle obstructions, or classification of primitive stable genera; those require additional arguments beyond a single three-vertex composition.}
{}

\subsection*{\bi{Acknowledgements}{}}
\bi{The authors used ChatGPT Pro to assist with literature searches, mathematical organization, symbolic and finite calculations, and bilingual drafting.}
{}


\begin{thebibliography}{99}

\bibitem{Bhargava}
M.~Bhargava, Higher composition laws I: A new view on Gauss composition,
and quadratic generalizations, \emph{Ann. of Math.} (2) \textbf{159}
(2004), 217--250.
\href{https://doi.org/10.4007/annals.2004.159.217}{doi:10.4007/annals.2004.159.217}.

\bibitem{Borel}
A.~Borel, Some finiteness properties of adele groups over number fields,
\emph{Publ. Math. Inst. Hautes \'Etudes Sci.} \textbf{16} (1963), 5--30.
\href{https://doi.org/10.1007/BF02684289}{doi:10.1007/BF02684289}.

\bibitem{CherlinMartinSaracino}
G.~Cherlin, G.~Martin, and D.~Saracino, Arities of permutation groups:
wreath products and $k$-sets, \emph{J. Combin. Theory Ser. A}
\textbf{74} (1996), 249--286.
\href{https://doi.org/10.1006/jcta.1996.0050}{doi:10.1006/jcta.1996.0050}.

\bibitem{Eisele}
F.~Eisele, The Picard group of an order and K\"ulshammer reduction,
\emph{Algebr. Represent. Theory} \textbf{24} (2021), 505--518.
\href{https://doi.org/10.1007/s10468-020-09957-x}{doi:10.1007/s10468-020-09957-x};
\href{https://arxiv.org/abs/1807.05110}{arXiv:1807.05110}.

\bibitem{Frohlich}
A.~Fr\"ohlich, The genus class group I,
\emph{J. Th\'eor. Nombres Bordeaux} \textbf{4} (1992), 97--111.
\href{https://www.numdam.org/item/JTNB_1992__4_1_97_0/}{Numdam original article}.

\bibitem{GillSpiga}
N.~Gill and P.~Spiga, Binary permutation groups: alternating and classical groups,
\emph{Amer. J. Math.} \textbf{142} (2020), 1--43.
\href{https://doi.org/10.1353/ajm.2020.0000}{doi:10.1353/ajm.2020.0000};
\href{https://arxiv.org/abs/1610.01792}{arXiv:1610.01792}.

\bibitem{GrochowQiaoStangeSun}
J.~A.~Grochow, Y.~Qiao, K.~E.~Stange, and X.~Sun,
On the complexity of isomorphism problems for tensors, groups, and
polynomials V: over commutative rings, preprint (2026),
\href{https://arxiv.org/abs/2611.00735v1}{arXiv:2611.00735v1}.

\bibitem{Jacobinski}
H.~Jacobinski, Genera and decompositions of lattices over orders,
\emph{Acta Math.} \textbf{121} (1968), 1--29.
\href{https://doi.org/10.1007/BF02391907}{doi:10.1007/BF02391907}.

\bibitem{LiuLiu0}
Chunqing Liu and Chuyu Liu, Exact catalysis and Galois orbits in Arithmetic Tensor Geometry,
Hexagon preprint \textbf{2612.07845v1} (2026).
\href{https://hexagonmath.org/2612.07845v1}{hexagonmath.org/2612.07845v1}.

\bibitem{LiuLiu1}
Chunqing Liu and Chuyu Liu, Denominator spectra and minimum catalyst width in
Arithmetic Tensor Geometry, Hexagon preprint \textbf{2612.08714v1} (2026).
\href{https://hexagonmath.org/2612.08714v1}{hexagonmath.org/2612.08714v1}.

\bibitem{Marseglia}
S.~Marseglia, Computing the ideal class monoid of an order,
\emph{J. Lond. Math. Soc.} (2) \textbf{101} (2020), 984--1007.
\href{https://doi.org/10.1112/jlms.12294}{doi:10.1112/jlms.12294};
\href{https://arxiv.org/abs/1805.09671}{arXiv:1805.09671}.

\bibitem{MarsegliaLocal}
S.~Marseglia, Local isomorphism classes of fractional ideals of orders in
\'etale algebras, \emph{J. Algebra} \textbf{673} (2025), 77--102.
\href{https://doi.org/10.1016/j.jalgebra.2025.02.030}{doi:10.1016/j.jalgebra.2025.02.030};
\href{https://arxiv.org/abs/2311.18571v2}{arXiv:2311.18571v2}.

\bibitem{Milne}
J.~S.~Milne, \emph{Class Field Theory}, version 4.03 (2020).
\href{https://www.jmilne.org/math/CourseNotes/CFT.pdf}{Author's course notes}.

\bibitem{ODorney}
E.~O'Dorney, Rings of small rank over a Dedekind domain and their ideals,
\emph{Res. Math. Sci.} \textbf{3} (2016), article 8.
\href{https://doi.org/10.1186/s40687-016-0054-0}{doi:10.1186/s40687-016-0054-0};
\href{https://arxiv.org/abs/1508.02777}{arXiv:1508.02777}.

\bibitem{OpenAI11}
OpenAI, Arithmetic tensor geometry, OpenAI Math Release,
December 11, 2026 edition.
\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/preprints/Arithmetic-tensor-geometry-December-11-2026/paper.pdf}{Fixed public manuscript};
\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/preprints/Arithmetic-tensor-geometry-December-11-2026/build/main.tex}{fixed source}.

\bibitem{OpenAI14}
OpenAI, Simultaneous adelic comparison and arithmetic tensor geometry,
OpenAI Math Release, December 14, 2026 edition.
\href{https://github.com/openai/math/blob/d8a83e95f2784780115951f4e26343f0de305676/preprints/Simultaneous-adelic-comparison-and-arithmetic-tensor-geometry-December-14-2026/paper.pdf}{Fixed public manuscript};
\href{https://github.com/openai/math/blob/d8a83e95f2784780115951f4e26343f0de305676/preprints/Simultaneous-adelic-comparison-and-arithmetic-tensor-geometry-December-14-2026/build/main.tex}{fixed source}.

\bibitem{Platonov}
V.~P.~Platonov, The problem of strong approximation and the Kneser--Tits
conjecture for algebraic groups, \emph{Math. USSR-Izv.} \textbf{3}
(1969), 1139--1147.
\href{https://doi.org/10.1070/IM1969v003n06ABEH000838}{doi:10.1070/IM1969v003n06ABEH000838}.

\bibitem{PlatonovAddendum}
V.~P.~Platonov, Addendum to the paper ``The problem of strong approximation
and the Kneser--Tits conjecture for algebraic groups'',
\emph{Math. USSR-Izv.} \textbf{4} (1970), 784--786.
\href{https://doi.org/10.1070/IM1970v004n04ABEH000932}{doi:10.1070/IM1970v004n04ABEH000932}.

\bibitem{RosenbergZelinsky}
A.~Rosenberg and D.~Zelinsky, Automorphisms of separable algebras,
\emph{Pacific J. Math.} \textbf{11} (1961), 1109--1117.
\href{https://doi.org/10.2140/pjm.1961.11.1109}{doi:10.2140/pjm.1961.11.1109}.

\bibitem{SmertnigVoight}
D.~Smertnig and J.~Voight, Definite orders with locally free cancellation,
\emph{Trans. Lond. Math. Soc.} \textbf{6} (2019), 53--86.
\href{https://doi.org/10.1112/tlm3.12019}{doi:10.1112/tlm3.12019}.
\href{https://jvoight.github.io/articles/defcancel-fixed-errata-101422.pdf}{Corrected author version, October 14, 2022}.

\bibitem{Strassen}
V.~Strassen, Relative bilinear complexity and matrix multiplication,
\emph{J. Reine Angew. Math.} \textbf{375/376} (1987), 406--443.
\href{https://doi.org/10.1515/crll.1987.375-376.406}{doi:10.1515/crll.1987.375-376.406}.

\bibitem{Voight}
J.~Voight, \emph{Quaternion Algebras}, Graduate Texts in Mathematics,
vol.~288, Springer, Cham, 2021.
\href{https://doi.org/10.1007/978-3-030-56694-4}{doi:10.1007/978-3-030-56694-4}.

\bibitem{Wilson}
J.~B.~Wilson, On automorphisms of groups, rings, and algebras,
\emph{Comm. Algebra} \textbf{45} (2017), 1452--1478.
\href{https://doi.org/10.1080/00927872.2016.1175617}{doi:10.1080/00927872.2016.1175617}.
Preprint title: \emph{Skolem--Noether for nilpotent products},
\href{https://arxiv.org/abs/1507.04406v2}{arXiv:1507.04406v2}.

\bibitem{Yu}
C.-F.~Yu, Notes on locally free class groups,
\emph{Bull. Inst. Math. Acad. Sin. (N.S.)} \textbf{12} (2017), 125--139.
\href{https://doi.org/10.21915/BIMAS.2017202}{doi:10.21915/BIMAS.2017202}.
\href{https://arxiv.org/abs/1506.04697v1}{arXiv:1506.04697v1}.
\end{thebibliography}
\end{document}